\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array,longtable,enumitem,xcolor}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\makeatother

\usepackage[obeyspaces,spaces,hyphens]{url}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{pdftitle={Endotactic permanence and quantitative recovery with vanishing reverse rates},pdfauthor={},pdfsubject={Endotactic permanence and reverse-rate recovery}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\U}{\R_{>0}^{d}}
\newcommand{\B}{\mathcal B}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\eps}{\varepsilon}

\newcommand{\calO}{\mathcal O}
\newcommand{\calI}{\mathcal I}
\newcommand{\calD}{\mathcal D}
\newcommand{\dd}{\,\mathrm d}

\DeclareMathOperator{\spanR}{span}

\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\cothh}{coth}
\DeclareMathOperator{\interior}{int}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\setlist{itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\title{Endotactic permanence and quantitative recovery with vanishing reverse rates}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a finite ordinary endotactic reaction network, measurable reaction rates in a fixed positive compact box admit a compact convex invariant absorbing set in every positive stoichiometric class. Global positive Carath\'eodory solutions are unique, and entry times are uniform over compact initial sets and all admitted rate histories. The argument combines the finite affine construction of OpenAI with an endotactic witness estimate that retains the reaction projection lengths. We then quantify what permanence permits as reverse rates shrink. For autonomous weakly reversible networks with $k_e=\bar k_e\varepsilon^{a_e}$, eventual reciprocal concentration bounds depend on the exponent spread $\Delta=a_+-a_-$ through $\varepsilon^{\Delta/(2H)}$, where $H>0$ is a network-dependent geometric constant chosen before the individual rates. In an explicit three-species system with small positive rate parameters $p$ and $h$, prepared concentrations have scales $ph^3$, $ph^2$, $ph$, and the worst-case prepared recovery time lies between $(400/1313)(p^2h^7)^{-1}$ and $(31/10)(p^2h^7)^{-1}$. A weighted inventory gives necessary restoration and depletion times from arbitrary positive seeds. Further results treat common clocks, reverse-exponent families and a conventional stochastic lower comparison. Two registered Lean developments support the permanence theorem, continuous dependence and selected deterministic quantitative results. Their precise coverage is separated from conventional extensions and numerical illustrations. Permanence at fixed positive rates supplies neither a uniform guarantee at zero reverse rate nor a global sharp-corridor recovery deadline.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:introduction}
Permanence asks for an eventual compact region inside a positive stoichiometric class. For mass-action systems this question separates the direction of the reaction vectors from the sizes and time dependence of their coefficients. Craciun, Nazarov and Pantea formulated the general endotactic permanence problem; Johnston, Pantea and Donnell state it as Conjecture~1.3 and give the ordinary-endotactic witness condition in Definition~3.1~\cite{CraciunNazarovPantea2013,JohnstonPanteaDonnell2016}. Strong endotacticity and weak reversibility provide important special cases~\cite{GopalkrishnanMillerShiu2014,BorosHofbauer2020,CraciunDeshpande2020}.

This paper develops the qualitative theorem and its reverse-rate consequences in one account. Part~\ref{part:uniform} proves permanence for ordinary endotactic networks under arbitrary measurable histories within a fixed positive rate box. The compact convex target is chosen before the initial compact set and history; the absorption deadline is chosen before the initial point and history. Existence and uniqueness are conclusions. The proof is for nonnegative real complexes. A registered formal statement also covers arbitrary signed real complexes on the positive orthant.

Part~\ref{part:reverse} asks what survives quantitatively when some coefficients approach zero. It treats autonomous weakly reversible networks with natural-number complexes and rates $k_e=\bar k_e\varepsilon^{a_e}$, with prefactors in a fixed positive box. For each fixed $\varepsilon>0$ the rates remain positive; the quantitative theorem tracks the deterioration of concentration bounds as $\varepsilon\downarrow0$. This is a parameter family, rather than a history whose coefficients vanish in time. Uniform permanence over one fixed rate box does not supply a bound uniform over these degenerating boxes.

\paragraph{The common geometric input and the new estimates.}
Both arguments use the attributed finite affine construction of OpenAI~\cite{OpenAI2026Boundedness,OpenAI2026Uniform,OpenAI2026Formal}. It supplies a concave, piecewise-affine barrier $F_h(x)=\min_{\ell\in I}\{r_\ell\cdot x+b_\ell(h)\}$. The offsets are chosen so that a slope active at $x=h^q$ approximates the logarithmic concentration profile $q=\log x/\log h$, even for a discontinuous pointwise tolerance. Thus the directions of the affine pieces encode which concentrations are near the small- or large-coordinate faces of a positive box. For ordinary endotacticity, a single forward witness below all adverse sources gives a rate-box drift margin after the projection lengths are retained. For weak reversibility, a return-path estimate across source-level cuts exposes the ratio of the largest and smallest rates. Convex plateaux and dyadic scale descent then supply absorption.

\paragraph{What the quantitative examples establish.}
The measurable-rate example in Section~\ref{u:sec:example} is neither weakly reversible nor strongly endotactic; its staged scalar clocks give a history-uniform operating deadline $347/16$. The reverse-rate example in Section~\ref{q:sec:coupled-proof} is a different, weakly reversible three-species network. Its sharp concentration scales and recovery upper bound require a declared prepared basin. An inventory preserved by the fast reactions supplies necessary recovery times from arbitrary positive seeds, but does not prove that every seed reaches the sharp corridor. The stochastic comparison supplies a lower bound on recovery duration, not a success probability or a stochastic upper deadline.

\paragraph{Evidence and organization.}
The conventional proofs are given here in full at their stated scope. Section~\ref{sec:formal} identifies the two registered formalization records, their selected statements and the remaining conventional or numerical components. The registered interfaces support the real-complex permanence theorem and a state-dependent inventory comparison. The stochastic and optimization arguments retain their conventional proofs, and declared numerical trajectories provide illustrations. Source and proof snapshots, historical receipts and computational files are preserved separately from the manuscript-only TeX archive. No proof development or numerical campaign was rerun to prepare this edition.

Part~\ref{part:uniform} contains the model, drift argument, solution construction and measurable-rate example. Part~\ref{part:reverse} gives the rate-spread theorem, the coupled-network certificate, recovery clocks, stochastic comparison and dimensional limitations. The final evidence section and Appendix~\ref{q:app:certificate} make the computational and formal boundaries explicit. Throughout, $E$ indexes reactions, $V$ denotes the comparison directions, $q$ the logarithmic exponent vector, and $\ell\in I$ an affine label. We use $P_c$ for a positive stoichiometric class, $C_h$ for an affine plateau, $D_*$ for the largest source degree and $h_0$ for a dyadic base. The scalar $p=uh$ is reserved for the rate parameters of the second example; the two examples have distinct reaction lists and assumptions. Part~\ref{part:reverse} reuses the geometric and absorption machinery proved in Part~\ref{part:uniform}.

\part{Uniform permanence under measurable rates}\label{part:uniform}
\section{Setting and main theorem}\label{u:sec:setting}

Let $E$ be a finite index set of reactions. For $e\in E$ let $y_e,y'_e\in\R^d_{\ge0}$
be its source and target complex and $\nu_e=y'_e-y_e$ its reaction vector. Parallel
reactions, self-loops ($\nu_e=0$) and the empty family are permitted. Put
\[
 S=\spanR_{\R}\{\nu_e:e\in E\},\qquad P_c=(c+S)\cap\U\quad(c\in\U).
\]
For $x\in\U$ and $y\in\R^d_{\ge0}$ write $x^{y}=\exp(\sum_i y_i\log x_i)$, the
usual monomial when $y$ has natural coordinates.

\begin{definition}[Ordinary endotacticity]\label{u:def:endo}
The network is \emph{endotactic} if for every $r\in\R^d$ and every $e\in E$,
\begin{equation}\label{u:eq:endo}
 r\cdot\nu_e<0\quad\Longrightarrow\quad
 \exists\,j\in E:\quad r\cdot\nu_j>0\ \text{ and }\ r\cdot y_j<r\cdot y_e .
\end{equation}
\end{definition}
All directions $r\in\R^d$ are tested, not only nonnegative ones (the latter would
give the weaker ``lower endotactic'' condition of~\cite{Pantea2012}). Nothing is
required of neutral reactions ($r\cdot\nu_e=0$), and the witness need not start at
a globally lowest source; requiring that defines strong
endotacticity~\cite{GopalkrishnanMillerShiu2014,JohnstonPanteaDonnell2016}.

Fix numbers $0<\underline k_e\le\overline k_e<\infty$ and put
\[
 \B=\prod_{e\in E}[\underline k_e,\overline k_e],\qquad
 f_k(x)=\sum_{e\in E}k_e\,x^{y_e}\,\nu_e\qquad(k\in\B,\ x\in\U).
\]
An \emph{admissible history} is a function $k:[0,\infty)\to\B$ each of whose
coordinates is Lebesgue measurable. A \emph{solution} from $x_0\in\U$ under $k$ is a
function $x:[0,\infty)\to\U$ that is absolutely continuous on every compact
interval, satisfies $x(0)=x_0$, and satisfies $x'(t)=f_{k(t)}(x(t))$ for almost
every $t$. Modifying $k$ on a null set changes neither the class of admissible
histories nor the solutions, so histories that are merely essentially bounded in
$\B$ are covered after a modification on one common null set ($E$ is finite).

\begin{theorem}[Uniform endotactic permanence]\label{u:thm:main}
Assume the network is endotactic. For every rate box $\B$ and every $c\in\U$ there
is a nonempty compact convex set $K\subset P_c$ such that:
\begin{enumerate}
\item every $x_0\in P_c$ and every admissible history have a unique global
 solution, and it stays in $P_c$; uniqueness is among all solutions in the above
 sense, with no a priori boundedness assumption;
\item $K$ is invariant: a solution starting in $K$ remains in $K$ for all $t\ge0$,
 under every admissible history;
\item for every compact $Q\subset P_c$ there is $T_Q\ge0$ such that every solution
 from every $x_0\in Q$ under every admissible history lies in $K$ for every
 $t\ge T_Q$.
\end{enumerate}
The set $K$ is chosen before $Q$, and $T_Q$ before $x_0$ and the history.
\end{theorem}

Compact containment in $P_c$ gives one positive lower bound and one finite upper
bound for every coordinate, valid after $T_Q$ for all histories; these constants
depend on the network, $\B$ and $c$, not on the history, and need not be uniform
across classes or boxes. If $d=0$ the state space is a point and there is nothing
to prove; if $S=\{0\}$ (empty family or only self-loops) then $P_c=\{c\}$ and
$K=\{c\}$ works with $T_Q=0$. The proof for $d\ge1$ occupies
Sections~\ref{u:sec:affine}--\ref{u:sec:solutions}. The argument handles a proper
stoichiometric subspace without modification; the class enters through the
neutral normals discussed in Section~\ref{u:sec:drift}.

\section{The finite affine geometric input}\label{u:sec:affine}

For $0<h<1$ put $B_h=[h,h^{-1}]^d$. Every $x\in B_h$ can be written uniquely as
$x=h^{q}$ coordinatewise, with $q=\log x/\log h\in[-1,1]^d$. Let $V\subset\R^d$ consist of the coordinate vectors $e_i$ and all nonzero
ordered differences of complexes occurring as sources or targets. This common
comparison set includes differences between different connected components and
will also be used for the cut estimates in Part~\ref{part:reverse}. For
$r\in[-1,1]^d$ define the tolerance
\begin{equation}\label{u:eq:tolerance}
 \vartheta(r)=\min\Bigl(\{1/2\}\cup
 \Bigl\{\frac{|r\cdot v|}{2\norm{v}_1}:v\in V,\ r\cdot v\ne0\Bigr\}\Bigr).
\end{equation}
Zero scalar products are omitted, so $\vartheta(r)>0$ for every $r$ and
$\vartheta(0)=1/2$; no continuity of $\vartheta$ is assumed or true.

\begin{lemma}[Affine approximation with discontinuous tolerance]\label{u:lem:affine}
There are a nonempty finite label set $I$, slopes $r_\ell\in[-1,1]^d$ ($\ell\in I$)
independent of $h$, offsets $b_\ell(h)\in\R$ defined for small $h>0$, and
$h_g\in(0,1)$ such that, whenever $0<h<h_g$, $q\in[-1,1]^d$, and $\ell$ attains the
minimum in
\[
 F_h(h^{q})=\min_{m\in I}\bigl\{r_m\cdot h^{q}+b_m(h)\bigr\},
\]
one has $\norm{q-r_\ell}_\infty<\vartheta(r_\ell)$.
\end{lemma}

This is the uniform form, Corollary~2.2, of Lemma~2.1 in~\cite{OpenAI2026Boundedness}
(reproved in~\cite[Section~2]{OpenAI2026Uniform}) applied with $m=d$, $[a,b]=[-1,1]$
and the tolerance~\eqref{u:eq:tolerance}. The lemma is graph independent: it concerns
only the finite set $V$ of comparison vectors. Its sequential statement covers every
fixed label, including ties; the uniform statement follows because a failure
sequence $h_\nu\to0$, $q_\nu\in[-1,1]^d$ with a violating active label would, by
finiteness and compactness, have a subsequence with one fixed label and convergent
exponents, contradicting the sequential bound for that label, the tolerance being
evaluated at the fixed slope throughout. The family, hence its finite set of slopes,
is fixed before the threshold $h_g$. The Lean port of this construction is
discussed in Section~\ref{sec:formal}.

Fix the family and define the positive separation
\begin{equation}\label{u:eq:gap}
 H=\min\bigl(\{1\}\cup\{|r_\ell\cdot v|/2:\ \ell\in I,\ v\in V,\ r_\ell\cdot v\ne0\}\bigr)>0 .
\end{equation}
Let $x=h^{q}\in B_h$ with $0<h<h_g$, let $\ell$ be active at $x$ and write
$r=r_\ell$. For $v\in V$ with $r\cdot v\ne0$,
\[
 |(q-r)\cdot v|\le\norm{q-r}_\infty\norm{v}_1<\vartheta(r)\norm{v}_1\le|r\cdot v|/2 ,
\]
and hence
\begin{equation}\label{u:eq:sign-close}
 \operatorname{sign}(q\cdot v)=\operatorname{sign}(r\cdot v),\qquad
 |q\cdot v|>|r\cdot v|/2\ge H .
\end{equation}
Since $x^{y}=h^{q\cdot y}$ and $0<h<1$, this gives the \emph{complex-ordering estimate}
\begin{equation}\label{u:eq:ratio}
 r\cdot y<r\cdot z\quad\Longrightarrow\quad x^{z}\le h^{H}x^{y}
 \qquad(x=h^{q}\in B_h,\ r=r_\ell\text{ active at }x),
\end{equation}
and the \emph{coordinate-sign estimate}: if $r_i\ne0$ then $q_i$ has the sign of
$r_i$ and $|q_i|>H$. Here $y,z$ are any complexes of the network. The positive gap $H$ belongs to
the fixed finite slope family; exact zero comparisons are omitted from its definition.

\section{Endotactic drift and the convex plateau}\label{u:sec:drift}

Call a slope $r$ \emph{neutral} if $r\cdot\nu_e=0$ for every $e$, that is,
$r\perp S$.

\begin{lemma}[One witness below all adverse sources]\label{u:lem:witness}
Let $r$ be nonneutral. There is $j\in E$ with $r\cdot\nu_j>0$ and
$r\cdot y_j<r\cdot y_e$ for every $e$ with $r\cdot\nu_e<0$.
\end{lemma}
\begin{proof}
If adverse reactions exist, pick $e_-$ minimizing $r\cdot y_e$ among them.
Condition~\eqref{u:eq:endo} gives $j$ with $r\cdot\nu_j>0$ and
$r\cdot y_j<r\cdot y_{e_-}\le r\cdot y_e$ for every adverse $e$. If no adverse
reaction exists, nonneutrality gives some $j$ with $r\cdot\nu_j>0$, and there is no
inequality to check.
\end{proof}

For each nonneutral slope $r=r_\ell$ of the fixed family choose such a witness
$j=j(\ell)$ and set
\[
 \alpha_r=\underline k_{j}\,(r\cdot\nu_{j})>0,\qquad
 \beta_r=\sum_{e:\,r\cdot\nu_e<0}\overline k_e\,|r\cdot\nu_e|\ \ge0 .
\]
Let $k\in\B$, $0<h<h_g$, $x=h^{q}\in B_h$, and let $\ell$ be active at $x$. Keeping
the witness term, discarding the other nonnegative terms, bounding the coefficients
by the box, and applying~\eqref{u:eq:ratio} to every adverse source gives
\begin{equation}\label{u:eq:drift}
 r\cdot f_k(x)\ \ge\ \alpha_r x^{y_j}-\sum_{r\cdot\nu_e<0}\overline k_e|r\cdot\nu_e|\,x^{y_e}
 \ \ge\ x^{y_j}\bigl(\alpha_r-h^{H}\beta_r\bigr).
\end{equation}
The coefficients retain the projection lengths $|r\cdot\nu_e|$ of each reaction. Since the family
is finite, there is $h_*\in(0,h_g)$ such that $h^{H}\beta_r\le\alpha_r/2$ for all
nonneutral slopes whenever $0<h<h_*$. Let $D_*=\max(\{0\}\cup\{\sum_iy_{e,i}:e\in E\})$.
Sources are nonnegative, so $x\in B_h$ implies $x^{y}\ge h^{D_*}$ for every source
$y$. If nonneutral slopes exist let $\alpha_*>0$ be the least of their $\alpha_r$.
Then for $0<h<h_*$, every $k\in\B$, and every $x\in B_h$,
\begin{equation}\label{u:eq:margin}
 r_\ell\cdot f_k(x)\ \ge\ \delta_h:=\tfrac12\alpha_*h^{D_*}>0
 \qquad\text{for every nonneutral label $\ell$ active at $x$.}
\end{equation}
A neutral slope has $r\cdot f_k(x)=0$ identically. If every slope is neutral the
strict statements below are vacuous and any $\delta_h>0$ may be used. All choices
so far depend on the network and $\B$ only.

\paragraph{The plateau at a class representative.}
Now fix $c\in\U$. Choose $h_c\in(0,h_g)$, depending on $c$, so that
$\norm{\log c/\log h}_\infty<H\le1$ whenever $0<h\le h_c$
(hence $c\in\interior B_h$), and reduce the drift threshold $h_*$ to be at most $h_c$. If a label $\ell$ is active
at $c$ and $r_{\ell,i}\ne0$ for some $i$, the coordinate-sign estimate would give
$|\log c_i/\log h|>H$; hence every slope active at $c$ is zero. Pick such a label
and put $M_h=F_h(c)$. Its branch is the constant $M_h$, so $F_h\le M_h$ on all of
$\R^d$, and every other constant branch is $\ge M_h$. Define the \emph{plateau}
\begin{equation}\label{u:eq:plateau}
 C_h=\{x\in\R^d:F_h(x)=M_h\}=\bigcap_{\ell\in I}\{x:r_\ell\cdot x+b_\ell(h)\ge M_h\},
\end{equation}
a closed convex polyhedron containing $c$.

\begin{lemma}[Compact plateau and classwise strict drift]\label{u:lem:plateau}
For every $0<h\le h_c$,
\[
 C_h\subset\interior B_{\sqrt h},\qquad C_h\ \text{is compact}.
\]
If in addition $h<h_*$ and $x\in(P_c\cap B_h)\setminus C_h$, every label active at $x$ is nonneutral, so
$r_\ell\cdot f_k(x)\ge\delta_h$ for every active $\ell$ and every $k\in\B$.
\end{lemma}
\begin{proof}
Let $x=h^{q}\in C_h\cap B_h$. The chosen zero-slope branch equals $M_h=F_h(x)$, so it
is active at $x$, and Lemma~\ref{u:lem:affine} with $\vartheta(0)=1/2$ gives
$|q_i|<1/2$, that is $\sqrt h<x_i<h^{-1/2}$: $C_h\cap B_h\subset\interior B_{\sqrt h}$.
Suppose some $z\in C_h$ lay outside $B_h$. Since $c\in\interior B_h$ and $C_h$ is
convex, the segment from $c$ to $z$ lies in $C_h$; its first point on the boundary
of $B_h$ would belong to $C_h\cap B_h$ yet not to $\interior B_{\sqrt h}$, a
contradiction. Hence $C_h\subset\interior B_{\sqrt h}$; it is closed and bounded,
hence compact.

If $r_\ell$ is neutral then $r_\ell\cdot x=r_\ell\cdot c$ on $c+S$, so the branch
$\ell$ is constant on the class with value $\ge F_h(c)=M_h$. At $x\in P_c$ with
$F_h(x)<M_h$ this branch is not minimal, so $\ell$ is not active. The remaining
active labels are nonneutral and~\eqref{u:eq:margin} applies.
\end{proof}

The classwise argument uses neutrality with respect to the whole subspace $S$;
individual reactions may have zero projection even for a nonneutral slope.

\section{Solutions, trapping, and uniform absorption}\label{u:sec:solutions}

\subsection{Carath\'eodory solutions for measurable histories}\label{u:sec:bridge}

On any compact positive box the finitely many monomials $x^{y_e}$ and their state
derivatives $\partial_i x^{y}=y_ix^{y}/x_i$ are bounded. Hence
$(t,x)\mapsto f_{k(t)}(x)$ is measurable in $t$, smooth in $x$ on $\U$, and bounded
and Lipschitz in $x$ on each compact positive box uniformly over all histories
with values in $\B$. These are the standard Carath\'eodory conditions
\cite[Chapter~2]{CoddingtonLevinson1955}, \cite[\S1]{Filippov1988}, and we record the
argument in the form used by the formal proof. Fix $x_0\in\U$, $s\ge0$, a closed
ball of radius $\rho$ about $x_0$ inside $\U$, a bound $A$ for $\norm{f_k}$ and a
Lipschitz constant $L$ for $f_k$ on that ball, uniform in $k\in\B$. For $\eta>0$
with $A\eta\le\rho$ and $L\eta<1$, the Picard map
\[
 (\mathcal Tu)(t)=x_0+\int_s^t f_{k(v)}(u(v))\,dv\qquad(t\in[s,s+\eta])
\]
sends continuous paths in the ball to continuous paths in the ball and is a
contraction; its fixed point is an integral solution, hence absolutely continuous
and a solution of the equation almost everywhere, and any two solutions agree on
$[s,s+\eta]$ by the same estimate. Repeating the construction yields a unique
maximal positive solution, and all its integral increments lie in the closed
subspace $S$, so it stays in the affine class $c+S$ as long as it exists.

Let $x$ be a solution segment in $B_h$ and put $g(t)=F_h(x(t))$. The minimum of
finitely many affine functions is Lipschitz with constant at most $d$ in the
maximum norm, so $g$ is absolutely continuous on every compact interval. At almost
every $t$ the curve, $g$, and each branch composition $t\mapsto r_\ell\cdot x(t)+b_\ell(h)$
are differentiable and the equation holds. If $\ell$ is active at such a $t$, the
nonnegative differentiable function (branch minus envelope) vanishes at $t$, so
its derivative there is zero and $g'(t)=r_\ell\cdot f_{k(t)}(x(t))$. This handles
ties among active branches without selecting one. Hence, while $x(t)\in P_c\cap B_h$,
\begin{equation}\label{u:eq:acdrift}
 g'(t)\ge0\quad\text{a.e.},\qquad g'(t)\ge\delta_h\quad\text{a.e. on }\{t:g(t)<M_h\},
\end{equation}
by Lemma~\ref{u:lem:plateau} and the neutral-slope identity. These are
almost-everywhere statements; nothing is assumed at switching times of the
active set.

\subsection{Trapping and global existence}\label{u:sec:trapping}

Let $x_0\in C_h\cap P_c$. Then $x_0\in\interior B_h$. While the maximal solution
stays in $B_h$, \eqref{u:eq:acdrift} and the fundamental theorem for absolutely
continuous functions make $g$ nondecreasing; since $g(0)=M_h$ and $g\le M_h$, the
solution stays in $C_h$. A first exit from $\interior B_h$ would be a point of
$C_h$ on the boundary of $B_h$, contradicting Lemma~\ref{u:lem:plateau}. So the
maximal solution stays in the compact positive set $C_h\cap(c+S)$.

If its maximal interval of existence ended at a finite $b$, the field bound $A$ on
a positive box containing $C_h$ would give $\norm{x(t)-x(s)}\le A|t-s|$, so $x(t)$
would converge as $t\uparrow b$ to a point $x_b$ of that compact set; local
existence from $x_b$ under the shifted history and concatenation of the integral
equations would extend the solution beyond $b$. Hence the solution is global and
positive. The same argument shows that $C_h\cap P_c$ is invariant for every
admissible history, and uniqueness among all solutions follows from local
Lipschitz uniqueness on overlapping compact intervals. For natural-number complexes the field is polynomial on all of $\R^d$. The registered real-complex uniqueness statement concerns positive competitors; no extension of the real-power field outside $\U$ is used.

\subsection{Finite entry from a common drift margin}\label{u:sec:entry}
The trapping and entry arguments use only compact plateau geometry, zero drift
for neutral slopes and a common positive drift margin for active nonneutral
slopes. Thus they apply with any such margin $\delta_h$; the endotactic estimate
\eqref{u:eq:margin} is one choice, and Part~\ref{part:reverse} will supply another.

Suppose a global positive solution stays in $P_c\cap B_h$ for all $t\ge a$.
Write $g(t)=F_h(x(t))$ and set
\begin{equation}\label{u:eq:exact-delay}
 b=a+\frac{M_h-F_h(x(a))}{\delta_h}.
\end{equation}
If $g(a)=M_h$, invariance applies immediately. Otherwise, until the first entry
into $C_h$, integration of $g'\ge\delta_h$ gives
$g(t)\ge g(a)+\delta_h(t-a)$. Continuity at $b$ then gives $g(b)\ge M_h$ if entry
has not occurred earlier. Since $F_h\le M_h$, entry occurs by $b$ and invariance
gives residence thereafter. With a known lower bound $A_h\le F_h(x(a))$ we may,
in particular, use the convenient deadline
\begin{equation}\label{u:eq:delay}
 a+\frac{M_h-A_h}{\delta_h}+1.
\end{equation}

\subsection{The dyadic scale iteration}\label{u:sec:iteration}

Choose one $h_0\in(0,1)$ below all thresholds above; it depends only on the network,
$\B$ and $c$. Define
\[
 h_n=h_0^{2^n},\qquad C_n=C_{h_n},\qquad F_n=F_{h_n},\qquad M_n=F_n(c)\qquad(n\ge0).
\]
These scales decrease to $0$ and satisfy $\sqrt{h_{n+1}}=h_n$, so
Lemma~\ref{u:lem:plateau} gives
\begin{equation}\label{u:eq:boxes}
 C_{n+1}\subset\interior B_{h_n}.
\end{equation}
The plateaux need not be nested; only~\eqref{u:eq:boxes} is used. By compactness
$A_n=\min_{x\in C_{n+1}}F_n(x)$ exists, and $A_n\le M_n$ because $c\in C_{n+1}$.
A solution trapped in $C_{n+1}\cap P_c$ from time $a$ on stays in $B_{h_n}$, so by
\eqref{u:eq:delay} it enters, and then stays in, $C_n$ by time $a+D_n$ where
\begin{equation}\label{u:eq:totaldelay}
 D_n=\frac{M_n-A_n}{\delta_{h_n}}+1,\qquad T_N=\sum_{n=0}^{N-1}D_n .
\end{equation}
By induction, a solution trapped in $C_N\cap P_c$ from time $0$ lies in $C_0$ for
all $t\ge T_N$, under every admissible history.

\paragraph{Proof of Theorem~\ref{u:thm:main}.}
Let $x_0\in P_c$. The numbers $|\log x_{0,i}|$ are finite and $|\log h_N|\to\infty$,
so there is $N$ with $\norm{\log x_0/\log h_N}_\infty<H$; by the coordinate-sign
estimate every slope active at $x_0$ at scale $h_N$ is zero, so $F_N(x_0)$ equals a
constant branch, which is $\ge M_N$, while $F_N\le M_N$; thus $x_0\in C_N$. Trapping
gives the unique global positive solution in $C_N\cap P_c$, and the iteration
places it in $C_0$ by time $T_N$. Put
\[
 K=C_0\cap(c+S).
\]
It contains $c$, is compact and convex, and lies in $\U$ by
Lemma~\ref{u:lem:plateau}, so $K\subset P_c$; it is invariant because $C_0\cap P_c$ and
$c+S$ are. This proves (1) and (2) and the absorption of each individual initial
state.

For (3) let $Q\subset P_c$ be compact. The coordinate logarithms are continuous on
$Q$, so $|\log x_i|\le A_Q$ on $Q$ for some $A_Q\ge0$, and one index $N$ with
$A_Q/|\log h_N|<H$ places all of $Q$ in $C_N$. The deadline $T_Q=T_N$ then works
for every $x_0\in Q$ and every admissible history. This common starting plateau is
what gives uniformity; the pointwise existence of entry times together with
compactness of $Q$ would not. \qed

Formula~\eqref{u:eq:totaldelay} is a rigorous bound in terms of the barrier data
$(M_n,A_n,\delta_{h_n})$. The affine construction does not make these data
efficiently computable, and Section~\ref{u:sec:example} shows that direct scalar
structure, when available, yields far better constants.

\subsection{Nonnegative real complexes}\label{u:sec:real}

The argument above requires regularity only on compact positive boxes. The polynomial extension available for natural complexes is not needed for the real-complex conclusion. For $y_e,y'_e\in\R^d_{\ge0}$ the monomials $x^{y}$ are smooth on $\U$,
bounded with bounded derivatives on compact positive boxes, and satisfy
$x^{y}\ge h^{D_*}$ on $B_h$ because the exponents are nonnegative; the comparison
set $V$ is still finite; and Lemma~\ref{u:lem:affine} concerns exponent vectors
$q\in[-1,1]^d$ only. Hence Theorem~\ref{u:thm:main} holds verbatim for nonnegative
real complexes, with uniqueness understood among solutions in $\U$, the domain
where the real-power field is defined. The argument gives this extension directly. The registered statement also covers real complexes; Section~\ref{sec:formal} records its exact scope.

\section{Immediate consequences}\label{u:sec:consequences}

\begin{proposition}[Uniform continuous dependence]\label{u:prop:dependence}
Let $C\subset\U$ be compact. There is $L\ge0$ depending on the network, $\B$ and
$C$ only, such that any two solutions $x,y$ under the same admissible history that
both remain in $C$ satisfy
\begin{equation}\label{u:eq:gronwall}
 \norm{x(t)-y(t)}\le\norm{x(0)-y(0)}\,e^{Lt}\qquad(t\ge0).
\end{equation}
In particular this applies on the invariant set $K$ of Theorem~\ref{u:thm:main}.
\end{proposition}
\begin{proof}
Let $L$ be a Lipschitz constant of $f_k$ on $C$, uniform over $k\in\B$. The two
integral equations give $q(t)\le q(0)+L\int_0^t q(s)\,ds$ for the continuous
function $q(t)=\norm{x(t)-y(t)}$. Put $U(t)=q(0)+L\int_0^tq(s)\,ds$; then $q\le U$,
$U$ is $C^1$ with $U'=Lq\le LU$, and $(e^{-Lt}U)'\le0$ gives $q\le U\le q(0)e^{Lt}$.
Only the auxiliary primitive $U$ is differentiated pointwise; the measurable field
enters in integral form.
\end{proof}

\begin{corollary}[Periodic operation]\label{u:cor:periodic}
Let $\tau>0$ and let an admissible history satisfy $k(t+\tau)=k(t)$ for almost
every $t\ge0$. Then there is a positive solution with $x(t+\tau)=x(t)$ for all
$t\ge0$, taking all its values in $K$.
\end{corollary}
\begin{proof}
The time-$\tau$ map $\Phi_\tau(z)=x_z(\tau)$ sends $K$ to itself by invariance and
is continuous by Proposition~\ref{u:prop:dependence}. Brouwer's fixed-point theorem,
applied in the affine hull of the nonempty compact convex set $K$, gives
$z\in K$ with $\Phi_\tau(z)=z$. The shifted curve $t\mapsto x_z(t+\tau)$ is
absolutely continuous on compact intervals, starts at $z$, and satisfies the
equation almost everywhere because translation preserves null sets and the
coefficients agree almost everywhere; by uniqueness it equals $x_z$.
\end{proof}

\begin{corollary}[Autonomous equilibria]\label{u:cor:equilibrium}
For every constant $k\in\B$, every positive stoichiometric class of an endotactic
network contains a positive equilibrium of $f_k$.
\end{corollary}
\begin{proof}
Write $f=f_k$ and $\Phi_s$ for its flow. For $\tau_n=1/(n+1)$, Brouwer gives
$z_n\in K$ with $\Phi_{\tau_n}(z_n)=z_n$; pass to a subsequence $z_n\to z_*\in K$.
With $A$ a bound for $\norm f$ on $K$, $\norm{\Phi_s(z_n)-z_n}\le As$ for
$0\le s\le\tau_n$, so these short arcs converge uniformly to $z_*$, and uniform
continuity of $f$ on $K$ gives
\[
 0=\frac{\Phi_{\tau_n}(z_n)-z_n}{\tau_n}=\frac1{\tau_n}\int_0^{\tau_n}f(\Phi_s(z_n))\,ds
 \longrightarrow f(z_*).
\]
\end{proof}
A fixed point of a single time-$\tau$ map could lie on a periodic orbit; the
shrinking times are needed. The permanence-plus-Brouwer route to equilibria has a
two-species antecedent in \cite[Remark~6.2]{CraciunNazarovPantea2013}; here it is
available at the general endotactic scope.

\begin{corollary}[Bounded multiplicative modulation]\label{u:cor:modulation}
If $k_e(t)=\bar k_e\theta_e(t)$ with $\bar k_e>0$ and measurable
$0<\underline\theta_e\le\theta_e(t)\le\overline\theta_e<\infty$, then
Theorem~\ref{u:thm:main} applies with
$\underline k_e=\bar k_e\underline\theta_e$ and
$\overline k_e=\bar k_e\overline\theta_e$. No slow-variation, switching-rate or
independence assumption is involved.
\end{corollary}

\begin{proposition}[State feedback with local hypotheses]\label{u:prop:feedback}
Let $k:[0,\infty)\times\U\to\B$ be jointly measurable and such that the closed-loop
field $(t,x)\mapsto f_{k(t,x)}(x)$ is bounded and Lipschitz in $x$ on every compact
positive box, uniformly in $t$. Then every positive initial state has a unique
global positive closed-loop solution, $K$ is invariant for it, and the deadline
$T_Q$ of Theorem~\ref{u:thm:main} applies to closed-loop solutions from $Q$.
\end{proposition}
\begin{proof}
The closed-loop field satisfies the Carath\'eodory conditions, so a local solution
exists and is unique. Along it, the evaluated history $t\mapsto k(t,x(t))$ is
measurable with values in $\B$, so the trapping argument of
Section~\ref{u:sec:trapping} applies to the local solution and confines it to a
compact positive plateau; the field bound then gives a limit at any finite
maximal time and local existence continues the solution. Only after global
existence is established is the evaluated history a global admissible history,
to which Theorem~\ref{u:thm:main} applies; its bounds and the starting plateau do not
depend on the feedback law.
\end{proof}

\section{A quantitative three-species example}\label{u:sec:example}

Consider the nondimensional system
\begin{equation}\label{u:eq:fixture}
 \dot a=c\,(k_1-k_2a^2),\qquad
 \dot b=ab\,(k_3-k_4b^2),\qquad
 \dot c=bc\,(k_5-k_6c^2),\qquad \tfrac12\le k_i(t)\le2,
\end{equation}
with six independent measurable coefficients. It is the mass-action system of the
six reactions of Figure~\ref{u:fig:network}.
\begin{figure}[ht]
\centering
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{ccc}
$C\xrightarrow{k_1}A+C$ & $A+B\xrightarrow{k_3}A+2B$ & $B+C\xrightarrow{k_5}B+2C$\\
$2A+C\xrightarrow{k_2}A+C$ & $A+3B\xrightarrow{k_4}A+2B$ & $B+3C\xrightarrow{k_6}B+2C$
\end{tabular}
\caption{Three inward reaction pairs with terminal targets. Each column has
sources $u$ and $u+2v$ and common target $u+v$, with $v=e_A,e_B,e_C$
respectively. For the direction $r=(0,1,0)$ the globally lowest sources are the
neutral ones in the first column.}
\label{u:fig:network}
\end{figure}

\subsection{Structural classification}\label{u:sec:classification}
For a pair $u\to u+v$, $u+2v\to u+v$ and a direction $r$: if $r\cdot v>0$ the first
reaction is a forward witness with source $u$ below the adverse source $u+2v$; if
$r\cdot v<0$ the roles are reversed; if $r\cdot v=0$ neither reaction is adverse.
Hence each pair, and their union, is endotactic in every real direction. The
reaction vectors are $\pm e_A,\pm e_B,\pm e_C$, so $S=\R^3$ and the positive class
is the whole open orthant. At $r=(0,1,0)$ the globally lowest sources $C$ and
$2A+C$ are neutral while the forward witness $A+B$ starts at level $1$, so the
network is not strongly endotactic. Each target is terminal, so the network is not
weakly reversible. It has nine complexes, three linkage classes, rank $3$ and
deficiency $9-3-3=3$; the displayed reaction graph is acyclic and cannot be complex
balanced at positive rates, since a terminal target receives positive influx and
has no outflux (this concerns the displayed realization; dynamically equivalent
realizations are not excluded here). Full rank excludes any nonzero linear
conservation law.

\subsection{Invariant boxes}\label{u:sec:boxes}
For a positive initial state put
\begin{equation}\label{u:eq:startup}
 m=\min(a_0,b_0,c_0,1/2),\qquad M=\max(a_0,b_0,c_0,2).
\end{equation}
The box $[m,M]^3$ is invariant for every admissible history: on a lower face of a
coordinate the bracket in its equation is at least $1/2-2m^2\ge0$, on an upper face
at most $2-M^2/2\le0$, and the remaining factors are positive. To make this a
rigorous almost-everywhere argument even with weak face signs, clamp the state to
the box, construct the bounded Lipschitz integral solution of the clamped field,
and note that the positive part of the distance of each coordinate to its interval
is absolutely continuous with nonpositive derivative a.e. where positive and zero
derivative a.e. where zero; starting from zero it stays zero, so the clamped
solution solves~\eqref{u:eq:fixture} and uniqueness proves invariance. The same face
signs, now strict ($9/50>0$ and $-9/8<0$), make the operating box
$[2/5,5/2]^3$ invariant. Enlarging the operating box beyond $[1/2,2]^3$ matters:
with $k_1=1/2$, $k_2=2$ and $a_0<1/2$ the first coordinate approaches $1/2$ from
below without reaching it in finite time.

\subsection{Clocks and scalar comparisons}\label{u:sec:comparisons}
Assume $(a_0,b_0,c_0)\in[1/10,10]^3$; by invariance all three coordinates stay in
$[1/10,10]$. Each coordinate has an \emph{operational clock}
\[
 \sigma_a(t)=\int_0^t c(s)\,ds,\qquad \sigma_b(t)=\int_0^t a(s)\,ds,\qquad
 \sigma_c(t)=\int_0^t b(s)\,ds,
\]
an absolutely continuous nondecreasing function whose derivative is the prefactor
of the corresponding equation. The startup box bounds every clock speed below by
$1/10$: $\sigma(t)\ge t/10$ for each clock.

\paragraph{The first coordinate (conventional).}
Since $\sigma_a$ is locally bi-Lipschitz with $\sigma_a'\ge1/10$, the substitution
$t\mapsto\sigma_a$ is valid for absolutely continuous equations and preserves the
almost-everywhere statements. In the clock $\sigma=\sigma_a$,
\[
 \tfrac12-2a^2\ \le\ \frac{da}{d\sigma}\ \le\ 2-\tfrac12a^2\qquad\text{a.e.}
\]
The Riccati comparison equations $a'=\frac12-2a^2$ from $a(0)=1/10$ and
$a'=2-\frac12a^2$ from $a(0)=10$ have the solutions
$\frac12\tanh(\sigma+\atanh\frac15)$ and $2\cothh(\sigma+\atanh\frac15)$, and the
positive-part argument with a local Lipschitz bound (valid for measurable
coefficients) gives
\begin{equation}\label{u:eq:aenvelopes}
 \tfrac12\tanh\bigl(\sigma+\atanh\tfrac15\bigr)\le a\le2\cothh\bigl(\sigma+\atanh\tfrac15\bigr).
\end{equation}
Both $a\ge2/5$ and $a\le5/2$ hold once $\sigma\ge\atanh\frac45-\atanh\frac15=\frac12\log6$,
hence for all
\begin{equation}\label{u:eq:Ta}
 t\ \ge\ T_a:=5\log6\ <\ 9,
\end{equation}
and they persist because the comparison envelopes move inward. The rounding
$5\log6<9$ is the exact inequality $e^{9/5}>\sum_{j=0}^{6}(9/5)^j/j!=7542629/1250000>6$.

\paragraph{The second and third coordinates (clocked linear comparison).}
Let $u\in\{b,c\}$ with clock $\sigma\in\{\sigma_b,\sigma_c\}$ and coefficients
$(k_+,k_-)\in\{(k_3,k_4),(k_5,k_6)\}$, so that $u'=\sigma'u(k_+-k_-u^2)$ almost
everywhere. Because $u$ is confined to $[1/10,10]$ and $v\mapsto v^{-2}$ is
Lipschitz there, $z=u^{-2}$ is absolutely continuous, and by the chain rule, for
almost every $t$,
\begin{equation}\label{u:eq:zode}
 z'=-2u^{-3}u'=\sigma'\bigl(-2k_+z+2k_-\bigr),\qquad\text{so}\qquad
 \sigma'(1-4z)\ \le\ z'\ \le\ \sigma'(4-z),
\end{equation}
using $k_+\ge1/2$, $k_-\le2$, $z>0$ and $\sigma'\ge0$. The relevant comparison is
stated in the clock directly, without changing the time variable.

\begin{lemma}[Clocked linear comparison]\label{u:lem:clocked}
Let $z,\sigma:[0,T]\to\R$ be absolutely continuous, $\beta\in\R$, and suppose
$z'(t)\le\sigma'(t)\bigl(\beta-z(t)\bigr)$ for almost every $t\in[0,T]$. Then
\[
 z(T)\ \le\ \beta+\bigl(z(0)-\beta\bigr)e^{-(\sigma(T)-\sigma(0))}.
\]
The symmetric statement with $\ge$ holds for a lower bound.
\end{lemma}
\begin{proof}
$\sigma$ is continuous, hence bounded by some $M$ on $[0,T]$, and $\exp$ is
Lipschitz on $(-\infty,M]$; so $w=e^{\sigma}(z-\beta)$ is absolutely continuous as
a product of absolutely continuous functions. Almost everywhere
$w'=e^{\sigma}\bigl(\sigma'(z-\beta)+z'\bigr)\le0$. Integrating,
$w(T)\le w(0)$, which is the claim after division by $e^{\sigma(T)}>0$.
\end{proof}
This lemma, including the composition step and the integration, is verified in
Lean (\lean{ac_clocked_linear_upper}; the constant-speed case is
\lean{ac_linear_upper}). Applied to~\eqref{u:eq:zode} with $z(0)=u_0^{-2}\in[1/100,100]$:
\begin{equation}\label{u:eq:zenvelopes}
 \tfrac14-\tfrac{6}{25}e^{-4\sigma(t)}\ \le\ z(t)\ \le\ 4+96\,e^{-\sigma(t)}\qquad(t\ge0).
\end{equation}
The upper bound on $z$ is a \emph{lower} bound on $u$: $u\ge2/5$ as soon as
$\sigma(t)\ge\log(128/3)$, and persistently so because $\sigma$ is nondecreasing.
The lower bound gives $u\le5/2$ as soon as $\sigma(t)\ge\frac14\log(8/3)$.

\subsection{Two certified deadlines}\label{u:sec:deadlines}
With the uniform clock floor $\sigma(t)\ge t/10$ alone,
\eqref{u:eq:zenvelopes} gives $u\ge2/5$ for $t\ge T_*:=10\log(128/3)$ and $u\le5/2$
for $t\ge\frac52\log(8/3)$; together with~\eqref{u:eq:Ta} this is the one-stage
certificate.

\begin{proposition}[One-stage certificate]\label{u:prop:38}
Every solution of~\eqref{u:eq:fixture} from $[1/10,10]^3$ lies in $[2/5,5/2]^3$ for
every $t\ge T_*=10\log(128/3)$, and $T_*<38$.
\end{proposition}
\begin{proof}
All deadlines in the preceding paragraph are at most $T_*$ since $5\log6<T_*$ and
$\frac52\log(8/3)<T_*$. The rounding is the exact rational inequality
\begin{equation}\label{u:eq:rational38}
 e^{19/5}\ \ge\ \sum_{j=0}^{9}\frac{(19/5)^j}{j!}=\frac{1968639501739}{44296875000}\ >\ \frac{128}{3},
\end{equation}
so $\log(128/3)<19/5$ and $T_*<38$.
\end{proof}

The one-stage bound of Proposition~\ref{u:prop:38} wastes the fact that the first
coordinate recovers early. Once
$a\ge2/5$, the clock $\sigma_b$ runs at speed at least $2/5$, and once $b\ge2/5$,
so does $\sigma_c$. Feeding these floors back in sequence gives a staged
certificate; the order matters, since assuming all three floors from the start
would be circular.

\begin{theorem}[Staged certificate]\label{u:thm:staged}
Every solution of~\eqref{u:eq:fixture} from $[1/10,10]^3$ under every admissible
history satisfies
\[
 a(t)\in[\tfrac25,\tfrac52]\ \ (t\ge9),\qquad
 b(t)\in[\tfrac25,\tfrac52]\ \ (t\ge\tfrac{65}{4}),\qquad
 c(t)\in[\tfrac25,\tfrac52]\ \ (t\ge\tfrac{347}{16}).
\]
In particular every such solution lies in $[0.4,2.5]^3$ for all $t\ge347/16=21.6875$,
hence for all $t\ge22$.
\end{theorem}
\begin{proof}
\emph{Upper bounds.} By~\eqref{u:eq:Ta}, $a\le5/2$ for $t\ge9$. For $u\in\{b,c\}$
the lower half of~\eqref{u:eq:zenvelopes} with $\sigma\ge t/10$ gives $z\ge4/25$,
i.e.\ $u\le5/2$, for $t\ge\frac52\log(8/3)$, and $\frac52\log(8/3)<\frac52<9$ since
$8/3<e$. So all upper bounds hold from $t=9$ on, and persist.

\emph{Stage $a$.} By~\eqref{u:eq:Ta}, $a(t)\ge2/5$ for all $t\ge9$; also $a\ge1/10$
for all $t\ge0$.

\emph{Stage $b$.} The clock $\sigma_b$ has $\sigma_b'=a\ge1/10$ a.e.\ on $[0,9]$ and
$\sigma_b'\ge2/5$ a.e.\ on $[9,\infty)$, so for $t\ge9$
\[
 \sigma_b(t)\ \ge\ \frac{9}{10}+\frac25\,(t-9),
\]
and the right side equals $19/5$ at $t=65/4$. By~\eqref{u:eq:zenvelopes} and
\eqref{u:eq:rational38}, $z_b(t)\le4+96e^{-19/5}<4+96\cdot\frac{3}{128}=\frac{25}{4}$
for $t\ge65/4$, that is $b(t)>2/5$ for all $t\ge65/4$.

\emph{Stage $c$.} Now $\sigma_c'=b\ge1/10$ a.e.\ on $[0,65/4]$ and $\sigma_c'\ge2/5$
a.e.\ on $[65/4,\infty)$, so for $t\ge65/4$
\[
 \sigma_c(t)\ \ge\ \frac{65}{40}+\frac25\Bigl(t-\frac{65}{4}\Bigr),
\]
which equals $19/5$ at $t=347/16$. The same comparison gives $c(t)>2/5$ for all
$t\ge347/16$. Finally $347/16<22$.
\end{proof}

The two clock identities $\frac9{10}+\frac25(\frac{65}4-9)=\frac{19}5$ and
$\frac{65}{40}+\frac25(\frac{347}{16}-\frac{65}4)=\frac{19}5$ are exact. Keeping the
exact stage times instead of rounding gives $T_a=5\log6$,
$T_b=\frac34T_a+\frac52\log\frac{128}{3}$ and $T_c=\frac34T_b+\frac52\log\frac{128}3$,
approximately $8.959$, $16.103$ and $21.461$; neither this nor $347/16$ is claimed
optimal. Table~\ref{u:tab:times} summarizes the deadlines.

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
Requirement & Deadline (exact) & Decimal & Rounded, certified\\
\midrule
$a\in[2/5,5/2]$ & $5\log6$ & $8.95880$ & $9$\\
$b,c\le5/2$ & $\tfrac52\log(8/3)$ & $2.45207$ & $9$\\
$b,c\ge2/5$, one stage & $10\log(128/3)$ & $37.53418$ & $38$\\
$b\ge2/5$, staged & $\tfrac34\,5\log6+\tfrac52\log(128/3)$ & $16.10264$ & $65/4=16.25$\\
$c\ge2/5$, staged & $\tfrac34T_b+\tfrac52\log(128/3)$ & $21.46053$ & $347/16=21.6875$\\
\bottomrule
\end{tabular}
\caption{Sufficient recovery deadlines in nondimensional time, uniform over all
measurable histories in $[1/2,2]^6$ and all startups in $[1/10,10]^3$. The decimal
column only evaluates the exact formulas; the certified column uses the rational
roundings proved in Lean.}
\label{u:tab:times}
\end{table}

Figure~\ref{u:fig:trajectories} shows illustrative trajectories under three declared
rate schedules; every sampled state after $347/16$ lies in the operating box, as
Theorem~\ref{u:thm:staged} requires, and the pictures show how far from tight the
deadline is for these particular histories.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{figures/operating_trajectories.pdf}
\caption{Illustrative trajectories under three declared schedules. The shaded
strip is the proved operating interval $[0.4,2.5]$ for each coordinate and the
dashed line is the staged deadline $347/16$. Colours distinguish $a,b,c$; line
styles distinguish the four startups $(0.1,0.1,0.1)$ (solid), $(10,10,10)$
(dashed), $(0.1,10,0.1)$ (dotted) and $(10,0.1,10)$ (dash-dotted). Constant rates
are $(0.5,2,0.5,2,0.5,2)$; periodic rates are
$k_i(t)=1.25+0.75\sin(2\pi t/8+(i-1)\pi/3)$; switching rates are $0.5$ when
$(\lfloor t/2\rfloor+i-1)\bmod3=0$ and $2$ otherwise, integrated segment by segment
at the exact switching times (SciPy LSODA, relative tolerance $10^{-9}$, absolute
tolerance $10^{-11}$). }
\label{u:fig:trajectories}
\end{figure}

\subsection{Dimensions and physical reading}\label{u:sec:dimensions}
Let $A=X_*a$, $B=X_*b$, $C=X_*c$ and $t_{\rm phys}=t_*t$ for declared positive
reference scales. The corresponding physical effective model is
\[
 \dot A=C(\kappa_1-\kappa_2A^2),\qquad \dot B=AB(\kappa_3-\kappa_4B^2),\qquad \dot C=BC(\kappa_5-\kappa_6C^2),
\]
with $k_1=t_*\kappa_1$, $k_2=t_*X_*^2\kappa_2$, $(k_3,k_5)=t_*X_*(\kappa_3,\kappa_5)$ and
$(k_4,k_6)=t_*X_*^3(\kappa_4,\kappa_6)$. The $\kappa_i$ carry different units
($\kappa_1$: time$^{-1}$; $\kappa_2$: concentration$^{-2}$time$^{-1}$; $\kappa_3,\kappa_5$:
concentration$^{-1}$time$^{-1}$; $\kappa_4,\kappa_6$: concentration$^{-3}$time$^{-1}$), so the
common dimensionless box $[1/2,2]^6$ is an assumption on scaled coefficients, not a
statement that unlike physical constants share a numerical range; whether useful
$X_*,t_*$ exist for given measured ranges must be checked case by case. The
physical startup and operating boxes are $[0.1X_*,10X_*]^3$ and $[0.4X_*,2.5X_*]^3$,
and the deadline is $22t_*$. Calibrating $t_*$ requires physical rate data.

The reduced full-rank system is an open, driven effective model. One mass-balanced
bookkeeping realization replaces the forward reactions by
$F_A+C\to A+C$, $F_B+A+B\to A+2B$, $F_C+B+C\to B+2C$ and the backward ones by
$2A+C\to A+C+W_A$, $A+3B\to A+2B+W_B$, $B+3C\to B+2C+W_C$, with maintained feed
reservoirs $F_\bullet$ and removed waste $W_\bullet$ absorbed into the effective
coefficients. This realization supplies open-system bookkeeping for effective cooperative
kinetics; its physical use requires specifying the maintained reservoirs and
the detailed reaction mechanisms.

\subsection{Limits of the fixed-box hypothesis and transition to Part II}\label{u:sec:limits}
The positive rate box fixes both a lower and an upper bound. For the endotactic
pair $A\rightleftarrows2A$ with $k_+(t)=k_-(t)=e^{-t}$, the operational clock has
finite total length and the logistic solution satisfies $a(t)\le e\,a_0$;
arbitrarily small startups therefore never reach a common positive floor.
For $0\rightleftarrows A$ with birth rate $1+t$ and death rate $1$, the equation
$a'=1+t-a$ has unbounded solutions.

Part~\ref{part:reverse} keeps the rates autonomous and strictly positive for each
$\eps>0$, while allowing their lower bounds to degenerate across a parameter
family. The resulting questions are quantitative: how the absorbing concentration
scales change, and how long an inventory can take to recover. Both use the shared geometry and absorption argument.

\part{Concentration scales and recovery with vanishing reverse rates}\label{part:reverse}
\section{Setting and main results}
\label{q:sec:statements}

\subsection{Autonomous weakly reversible networks}
We use the reaction indices $E$, vectors $\nu_e$, field $f_k$, stoichiometric
subspace $S$, classes $P_c$ and boxes $B_h$ of Sections~\ref{u:sec:setting}--\ref{u:sec:affine}.
In this part complexes lie in $\N^d$, $d\ge1$, and the rates are constant in time;
their prefactors may depend on $\eps$. Thus the positive Carath\'eodory solutions
of Part~\ref{part:uniform} are $C^1$ solutions here.

A network is \emph{weakly reversible} when every reaction lies on a directed
cycle. Such a network is endotactic: if a reaction has negative projection in a
direction $r$, a return path crosses upward from below its source level,
providing the witness in Definition~\ref{u:def:endo}. Consequently
Theorem~\ref{u:thm:main}, applied to a singleton rate box, supplies global positive
solutions for every positive constant rate vector. The task below is to quantify
their eventual containment as that rate vector degenerates.

\subsection{The general theorem}

\begin{theorem}[General rate-dependent containment]\label{q:thm:general}
For every finite weakly reversible network with $d\ge1$ species there is $H>0$, depending on the network alone, with the following property. Fix a positive class representative $c$ and prefactor bounds $0<\kappa_-\le\kappa_+$. There is $\alpha\in(0,1)$, depending on the network, $c$, $\kappa_\pm$ only, such that for all
\[
0\le a_-\le a_+,\qquad a_e\in[a_-,a_+],\qquad 0<\eps\le1,\qquad \bar k_e\in[\kappa_-,\kappa_+],
\]
the rates $k_e=\bar k_e\eps^{a_e}$ admit a global forward solution from every $x_0\in P_c$, and every global forward solution from $x_0$ has a finite $T\ge0$ such that for all $t\ge T$ and every coordinate $i$,
\begin{equation}\label{q:eq:general-bound}
 \sqrt\alpha\,\eps^{\Delta/(2H)}\le x_i(t)\le\alpha^{-1/2}\eps^{-\Delta/(2H)},\qquad \Delta=a_+-a_-.
\end{equation}
The entry time $T$ may depend on $x_0$ and on the rate data.
\end{theorem}

The bound depends on the \emph{spread} of the exponents, not on their common level. Multiplying every rate by $\eps^{a}$ changes the clock but not the phase portrait (Corollary~\ref{q:cor:clock}), so a common offset cannot affect concentration geometry; it does affect physical time. An empty reaction set gives constant solutions and singleton classes and is covered trivially. The constants $H$ and $\alpha$ are existence constants: $H$ is a finite minimum over the slope data of the affine construction, and $\alpha$ is chosen from the class threshold and rate-margin inequality; Section~\ref{q:sec:effective-H} discusses what blocks their numerical extraction.

\subsection{The coupled network and the prepared basin}
Consider the four reversible pairs
\begin{equation}\label{q:eq:reactions}
 2Y+Z\ \rightleftharpoons\ 2X,\qquad X+2Z\ \rightleftharpoons\ 2Y,\qquad 2X+Y\ \rightleftharpoons\ 2Z,\qquad 3Z\ \rightleftharpoons\ X,
\end{equation}
with forward rate constants $a_1,a_2,a_3,K$ and reverse rate constants $b_1p^2,\ b_2p^2,\ b_3ph^6,\ b_4p^2$, where $p=uh$. The admitted parameter rectangle is
\begin{equation}\label{q:eq:parameters}
 0<h\le\tfrac1{600},\qquad 0<u\le\tfrac1{20},\qquad a_1,a_2,a_3,b_1,b_2,b_3,b_4\in\big[\tfrac{99}{100},\tfrac{101}{100}\big],\qquad K\in\big[\tfrac{99}{25},\tfrac{101}{25}\big].
\end{equation}
The net currents and the literal mass-action field are
\begin{equation}\label{q:eq:currents}
\begin{aligned}
 J_1&=a_1y^2z-b_1p^2x^2, & J_2&=a_2xz^2-b_2p^2y^2,\\
 J_3&=a_3x^2y-b_3ph^6z^2, & J_4&=Kz^3-b_4p^2x,\\
 \dot x&=2J_1-J_2-2J_3+J_4, & \dot y&=-2J_1+2J_2-J_3,\qquad \dot z=-J_1-2J_2+2J_3-3J_4.
\end{aligned}
\end{equation}
For positive states define the inventory, the inventory coordinate and two shape coordinates
\begin{equation}\label{q:eq:coordinates}
\begin{gathered}
 W=6x+5y+2z,\qquad Q=\frac{W}{2ph},\qquad A=\frac{x}{ph^3Q^3},\qquad B=\frac{y}{ph^2Q^2},\\
 C=1-3h^2AQ^2-\tfrac52hBQ,
\end{gathered}
\end{equation}
so that $x=ph^3AQ^3$, $y=ph^2BQ^2$ and $z=phQC$.

\paragraph{Why these coordinates and boxes?}
The vector $(6,5,2)$ annihilates the reaction vectors of pairs $1,2,4$, so these
fast reactions preserve $W$; only pair $3$ changes it. In a $Z$-dominated state,
$z\approx W/2=phQ$. Balancing the leading fast $X$ terms gives
\[
 Kz^3\approx b_4p^2x\quad\Longrightarrow\quad
 x\approx\frac{K}{b_4}\,ph^3Q^3.
\]
The leading $Y$ balance is $J_1\approx J_2$, or
$a_1y^2z\approx a_2xz^2$, and therefore
\[
 y\approx\sqrt{\frac{a_2K}{a_1b_4}}\,ph^2Q^2.
\]
At nominal prefactors these shape coordinates are centered at $A=4$, $B=2$.
The positive inventory input is $13b_3ph^6z^2$, whose scale after division by
$2ph$ is $p^2h^7Q^2$; this identifies the slow clock $\lambda=p^2h^7$.
At the same leading balance, the slow residual is $1-32Q^6$, with zero
$Q=2^{-5/6}\in(1/2,3/4)$. The inner intervals below surround these balances,
while the wider outer box provides a preparation margin. This scaling argument
motivates the choices; Section~\ref{q:sec:coupled-proof} verifies them for the
full coupled field by exact differential identities and interval inequalities.
The prepared outer basin and the inner target are the preimages under $(A,B,Q)$ of
\begin{equation}\label{q:eq:regions}
 \calO=[3,5]\times[1,3]\times[\tfrac14,1],\qquad \calI=[\tfrac72,\tfrac92]\times[\tfrac32,\tfrac52]\times[\tfrac12,\tfrac34].
\end{equation}
Membership in $\calO$ is a condition on the initial state only; no future behaviour is assumed.

\begin{theorem}[Prepared-basin concentration scales and recovery]\label{q:thm:coupled}
Assume~\eqref{q:eq:parameters} and write $\lambda=p^2h^7$. Every positive initial state with $(A(0),B(0),Q(0))\in\calO$ admits a global positive solution of~\eqref{q:eq:currents}. Every such solution remains in the preimage of $\calO$ and satisfies, for all $t\ge0$,
\begin{equation}\label{q:eq:sharp-bounds}
 \tfrac3{64}\,ph^3\le x(t)\le5\,ph^3,\qquad \tfrac1{16}\,ph^2\le y(t)\le3\,ph^2,\qquad \tfrac18\,ph\le z(t)\le ph.
\end{equation}
It lies in the preimage of $\calI$ for every $t\ge(31/10)\lambda^{-1}$. For the prepared initial state
\begin{equation}\label{q:eq:witness}
 x_0=\frac{ph^3}{16},\qquad y_0=\frac{ph^2}{8},\qquad z_0=\frac{ph}{4}\Big(1-\frac54h-\frac34h^2\Big),
\end{equation}
which has $(A,B,Q)(0)=(4,2,\tfrac14)$, every time $T\ge0$ at which the solution is in the target satisfies
\begin{equation}\label{q:eq:time-bounds}
 T\ \ge\ \frac{400}{1313}\,\lambda^{-1}\ \approx\ 0.3046\,\lambda^{-1}.
\end{equation}
\end{theorem}

Thus the worst-case prepared recovery time is pinned between $0.3046\,\lambda^{-1}$ and $3.1\,\lambda^{-1}$, a ratio of $40703/4000\approx10.18$, uniformly over~\eqref{q:eq:parameters}. The three concentration orders in~\eqref{q:eq:sharp-bounds} hold along every prepared trajectory with the displayed parameter-independent constants. The witness trajectory supplies the matching recovery order.

\begin{remark}[Reciprocal inventory comparison]
The constants $400/1313$ and $31/10$ result from comparing $1/Q$: its derivative
cancels the factor $Q^2$ in $\dot Q$ (Section~\ref{q:sec:capture}).
The resulting certified window can be compared with the sampled entry near
$0.358\,\lambda^{-1}$ in Figure~\ref{q:fig:trajectory}.
\end{remark}

\section{Proof of the general theorem}
\label{q:sec:general-proof}

\subsection{The common affine geometry}\label{q:sec:imported}
Use the family $I$, slopes $r_\ell$, offsets $b_\ell(h)$, tolerance $\vartheta$
and threshold $h_g$ from Lemma~\ref{u:lem:affine}. The comparison set $V$ already
contains every complex difference, so the gap $H\in(0,1]$ in~\eqref{u:eq:gap}
is fixed by the network before its rates are chosen. For an active label at
$x=h^q\in B_h$, the sign and ordering estimates
\eqref{u:eq:sign-close}--\eqref{u:eq:ratio} apply. Weak reversibility supplies
the additional return paths needed to turn these geometric estimates into an
explicit margin in terms of the rate spread.

\subsection{The quantitative cut-drift lemma}
Use the maximum source degree $D_*$ defined in Section~\ref{u:sec:drift}. For $x\in B_h$ every source monomial satisfies $x^{y_e}\ge h^{D_*}$. Let $k_0>0$ be a lower bound for all rates and assume the \emph{rate margin}
\begin{equation}\label{q:eq:rate-margin}
 h^{H}\sum_e k_e\ \le\ \frac{k_0}{2}.
\end{equation}

\begin{lemma}[Quantitative cut drift]\label{q:lem:drift}
Let $0<h<h_g$, $x=h^q\in B_h$, and let $\ell$ be active at $x$ with slope $r=r_\ell$. Then $r\cdot f_k(x)\ge0$. If moreover $r\notin S^\perp$, then
\begin{equation}\label{q:eq:drift}
 r\cdot f_k(x)\ \ge\ H\,k_0\,h^{D_*}.
\end{equation}
\end{lemma}

\begin{proof}
Order the complexes by the level $r\cdot y$ and consider the finitely many distinct levels $L_1<\dots<L_m$. For two complexes $y,z$ with $r\cdot z>r\cdot y$ the difference $z-y\in V$ has $r\cdot(z-y)\ge2H$ by~\eqref{u:eq:gap}, so by~\eqref{u:eq:sign-close} $q\cdot(z-y)>H$ and
\[
 x^{z}=h^{q\cdot z}=h^{q\cdot(z-y)}x^{y}\le h^{H}x^{y}.
\]
Fix a cut between consecutive levels $L_j<L_{j+1}$. Each reaction crossing the cut downward (source above, product below) has, by weak reversibility, a directed return path, which must cross the cut upward somewhere; hence if any reaction crosses the cut downward, some reaction $e^*$ crosses it upward. Let $w=y_{e^*}$, which lies at or below $L_j$. Every downward source $v$ lies at or above $L_{j+1}$, so $x^{v}\le h^Hx^{w}$. The total downward flux through the cut is therefore at most $h^H(\sum_ek_e)x^w\le(k_0/2)x^w$ by~\eqref{q:eq:rate-margin}, while the upward flux is at least $k_{e^*}x^w\ge k_0x^w$. The net upward flux across a crossed cut is thus at least $(k_0/2)x^w\ge(k_0/2)h^{D_*}$; a cut with upward crossings only has positive net flux, and a cut with no crossing has zero net flux.

Writing $r\cdot f_k(x)=\sum_ek_ex^{y_e}(r\cdot y'_e-r\cdot y_e)$ and telescoping each level difference over the cuts it spans gives
\[
 r\cdot f_k(x)=\sum_{j=1}^{m-1}(L_{j+1}-L_j)\cdot(\text{net upward flux across cut }j)\ \ge0 .
\]
Each gap $L_{j+1}-L_j$ is at least $2H$ by~\eqref{u:eq:gap}. If $r\notin S^\perp$, some reaction has $r\cdot y'_e\neq r\cdot y_e$, so at least one cut is crossed, and the sum is at least $2H\cdot(k_0/2)h^{D_*}$. If $r\in S^\perp$ all level differences vanish and the work is zero.
\end{proof}

\subsection{Applying the shared plateau and entry argument}
For the chosen representative $c$, take the class threshold $h_c<h_g$ as in
Section~\ref{u:sec:drift}, so that
\begin{equation}\label{q:eq:class-threshold}
 \norm{\log c/\log h}_\infty<H\le1\qquad(0<h\le h_c).
\end{equation}
In particular $c\in\interior B_h$. Write $M_h=F_h(c)$ and use the same plateau
$C_h=\{x:F_h(x)=M_h\}$ as in~\eqref{u:eq:plateau}.

Lemma~\ref{u:lem:plateau} gives compact convex containment
$C_h\subset\interior B_{\sqrt h}$ directly from the common affine family.

\begin{lemma}[Invariance and entry at one scale]\label{q:lem:entry}
Let $0<h\le h_c$, let $k$ satisfy~\eqref{q:eq:rate-margin} with lower bound $k_0$,
and let $x$ be a global forward solution in $P_c$.
\begin{enumerate}[label=(\alph*)]
\item If $x(a)\in C_h$ then $x(t)\in C_h$ for all $t\ge a$.
\item If $x(t)\in B_h$ for all $t\ge a$, then $x(t)\in C_h$ for every
\[
 t\ge a+\frac{M_h-F_h(x(a))}{Hk_0h^{D_*}}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The neutral-branch argument of Lemma~\ref{u:lem:plateau} excludes active slopes
in $S^\perp$ off $C_h$. Lemma~\ref{q:lem:drift} therefore supplies the common
margin $\delta_h=Hk_0h^{D_*}$. Apply the trapping argument of
Section~\ref{u:sec:trapping} and the height-deficit deadline
\eqref{u:eq:exact-delay}; autonomous $C^1$ solutions satisfy the same
absolutely continuous envelope calculation.
\end{proof}

\subsection{Rate margin and the dyadic scale chain}
Let $m\ge1$ be the number of reactions, $k_e=\bar k_e\eps^{a_e}$, $\Delta=a_+-a_-$. Then $k_e\ge\kappa_-\eps^{a_+}=:k_0$ and $\sum_ek_e\le m\kappa_+\eps^{a_-}$. Choose
\begin{equation}\label{q:eq:alpha}
 0<\alpha<h_c\qquad\text{with}\qquad \alpha^{H}\,m\,\kappa_+\le\frac{\kappa_-}{2},
\end{equation}
and put $h_*=\alpha\,\eps^{\Delta/H}\le\alpha$. For every $0<h\le h_*$,
\[
 h^H\sum_ek_e\le\alpha^H\eps^{\Delta}\,m\kappa_+\eps^{a_-}\le\frac{\kappa_-}{2}\eps^{a_+}=\frac{k_0}2 ,
\]
which is~\eqref{q:eq:rate-margin}. Note that $\alpha$ depends on the network (through $H$, $m$, $h_c$), on $c$ (through $h_c$) and on $\kappa_\pm$, and on nothing else.

\begin{proof}[Proof of Theorem~\ref{q:thm:general}]
Theorem~\ref{u:thm:main} gives global positive solutions for these fixed rates,
and every solution remains in $P_c$. At every scale $h\le h_*$ the preceding
rate-margin estimate and Lemma~\ref{q:lem:entry} give invariance and finite entry.
Apply the dyadic descent of Section~\ref{u:sec:iteration} with base $h_0=h_*$:
$h_n=h_0^{2^n}$ and $C_{h_{n+1}}\subset\interior B_{h_n}$.
For any initial state, $\norm{\log x_0/\log h_n}_\infty<H$ for sufficiently large
$n$, so the zero-slope argument places it in $C_{h_n}$. The finite chain of
entry estimates then gives eventual residence in
$C_{h_*}\subset\interior B_{\sqrt{h_*}}$.
Since $\sqrt{h_*}=\sqrt\alpha\,\eps^{\Delta/(2H)}$, this is
\eqref{q:eq:general-bound}. The finite number of steps and their deadlines
may depend on the seed and rate data.
\end{proof}

\begin{remark}[Explicit single-scale deadline]
Slopes have coordinates in $[-1,1]$, so $F_h$ is $1$-Lipschitz in $\ell^1$ and $0\le M_h-F_h(x)\le\|c-x\|_1\le2d/h$ on $B_h$. Lemma~\ref{q:lem:entry}(b) therefore gives the explicit deadline $a+2d\,\eps^{-a_+}h^{-(D_*+1)}/(H\kappa_-)$ for entering $C_h$ from a box-contained trajectory. Summing over the chain gives an explicit, seed-dependent total deadline. The formal statement keeps the sharper height-deficit form.
\end{remark}

\subsection{On the effectiveness of \texorpdfstring{$H$ and $\alpha$}{H and alpha}}
\label{q:sec:effective-H}
Given an explicit affine family, the remaining choices are finite:
$H$ is the minimum in~\eqref{u:eq:gap}, $h_c$ satisfies
\eqref{q:eq:class-threshold}, and $\alpha$ satisfies~\eqref{q:eq:alpha}.
The construction used here supplies the family existentially. Its induction on
dimension chooses layer thresholds through limiting comparisons of offsets known
to be $o(h^{-1})$. Extracting a network-specific numerical $H$ therefore requires
making those choices and the uniform activity threshold explicit. This is the
constructive step left open by the present proof.

The inventory clocks of Theorem~\ref{q:thm:global-clocks} and
Section~\ref{q:sec:bottleneck} instead use directly available data: a left null
vector of the fast stoichiometry, the slow rate constants and regional bounds on
the slow source monomials. Corollary~\ref{q:cor:scaling} also applies these clocks
after entry into the general reciprocal box. Thus geometric containment and
inventory replenishment have separate quantitative inputs.

\section{The coupled network}
\label{q:sec:coupled-proof}

\subsection{Stoichiometry and the neutral inventory}
The four forward reaction vectors of~\eqref{q:eq:reactions} are the columns of
\begin{equation}\label{q:eq:stoich}
 \nu=\begin{pmatrix}2&-1&-2&1\\-2&2&-1&0\\-1&-2&2&-3\end{pmatrix},
\end{equation}
and the first three columns have determinant $-13$. Hence $S=\R^3$: every positive stoichiometric class is the whole open orthant, and there is no nonzero linear conservation law. In particular no positive mass assignment makes~\eqref{q:eq:reactions} a closed system; it is an effective open network. Nevertheless $\ell=(6,5,2)$ annihilates columns $1$, $2$ and $4$, and the full field satisfies the exact identity
\begin{equation}\label{q:eq:neutral}
 \dot W=-13\,J_3,\qquad W=6x+5y+2z ,
\end{equation}
for every choice of prefactors. Only the reaction pair $2X+Y\rightleftharpoons2Z$ changes $W$, and its reverse direction, with rate constant $b_3ph^6$, is the only process that increases it. This is the structural source of slow recovery.

\subsection{Normalised coordinates and three clocks}
For reference, $p=uh$, $W=6x+5y+2z$ and $\lambda=p^2h^7$. The coordinate
definitions and characteristic inverse speeds are
\begin{center}\small
\begin{tabular}{lll}
\toprule
Coordinate & Definition & Characteristic time\\
\midrule
$A$ & $x/(ph^3Q^3)$ & $p^{-2}$\\
$B$ & $y/(ph^2Q^2)$ & $(p^2h^3)^{-1}$\\
$Q$ & $W/(2ph)$ & $\lambda^{-1}=(p^2h^7)^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
\nopagebreak[4]
The exact equations below retain the additional powers of $Q$ in each derivative.
On the preimage of $\calO$ under~\eqref{q:eq:coordinates}, the admitted rectangle gives
\begin{equation}\label{q:eq:C-bound}
 \tfrac12\ \le\ 1-15h^2-\tfrac{15}{2}h\ \le\ C\ \le\ 1,
\end{equation}
so the map $(A,B,Q)\mapsto(x,y,z)=(ph^3AQ^3,\,ph^2BQ^2,\,phQC)$ is positive and nonsingular there. Differentiating the full literal field~\eqref{q:eq:currents}, including the derivatives of $Q$ inside $A$ and $B$, gives exact equations with three separated characteristic speeds,
\begin{equation}\label{q:eq:three-fields}
 \dot A=p^2R_A,\qquad \dot B=p^2h^3Q^3R_B,\qquad \dot Q=\tfrac{13}{2}\,p^2h^7\,Q^2R_Q ,
\end{equation}
where, with $G=a_3A^2BQ^6-b_3C^2$,
\begin{align}
 R_A&=KC^3-b_4A+h^2Q^2\big(2a_1B^2C-a_2AC^2\big)-2b_1uh^4A^2Q^3+b_2uh^2B^2Q\notag\\
 &\qquad-2a_3h^5A^2BQ^5+\frac{2b_3h^5C^2}{Q}+\frac{39}{2}Ah^7QG,\label{q:eq:RA}\\
 R_B&=2\big(a_2AC^2-a_1B^2C\big)+2b_1uh^2A^2Q-\frac{2b_2uB^2}{Q}-a_3h^3A^2BQ^3+\frac{b_3h^3C^2}{Q^3}+\frac{13Bh^4G}{Q^2},\label{q:eq:RB}\\
 R_Q&=b_3C^2-a_3A^2BQ^6 .\label{q:eq:RQ}
\end{align}
Equations~\eqref{q:eq:three-fields} express the full coupled mass-action system exactly in the new coordinates. The transformation separates characteristic clocks $p^2$, $p^2h^3$, $p^2h^7$ and exposes useful signs; on the reference path $h=t$, $u=t^5$, $\eps=t^{12}$ these are $t^{12},t^{15},t^{19}$.

\subsection{The corridor certificate}
\begin{lemma}[Continuous corridor certificate]\label{q:lem:corridor}
Under~\eqref{q:eq:parameters} the following inequalities hold for all $(A,B,Q)$ in the indicated sets, simultaneously at face intersections and uniformly over the parameter and prefactor boxes.
\begin{enumerate}[label=(\alph*)]
\item \emph{Outer faces.} $R_A>0$ on $\{A=3\}\cap\calO$ and $R_A<0$ on $\{A=5\}\cap\calO$; $R_B>0$ on $\{B=1\}\cap\calO$ and $R_B<0$ on $\{B=3\}\cap\calO$; $R_Q>0$ on $\{Q=\tfrac14\}\cap\calO$ and $R_Q<0$ on $\{Q=1\}\cap\calO$.
\item \emph{Inner faces.} The same six strict sign statements on the faces of $\calI$.
\item \emph{Entry slabs with margins.}
\begin{center}\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lll}
\toprule
slab (other coordinates) & lower slab & upper slab\\
\midrule
$A$ ($B,Q$ in outer ranges) & $R_A\ge\tfrac14$ for $3\le A\le\tfrac72$ & $R_A\le-\tfrac14$ for $\tfrac92\le A\le5$\\
$B$ ($A$ inner, $Q$ outer) & $R_B\ge1$ for $1\le B\le\tfrac32$ & $R_B\le-1$ for $\tfrac52\le B\le3$\\
$Q$ ($A,B$ inner) & $R_Q\ge\tfrac1{10}$ for $\tfrac14\le Q\le\tfrac12$ & $R_Q\le-\tfrac1{10}$ for $\tfrac34\le Q\le1$\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
\end{lemma}

\begin{proof}
Each of the eighteen statements is an inclusion of the range of a rational function of thirteen variables ($h,u,Q,A,B$ and the eight prefactors) over a rational box in a rational interval with the required sign or margin. We verify it by interval arithmetic~\cite{MooreKearfottCloud2009,Tucker2011}: constants and variable boxes initialise an induction over the expression tree; addition adds endpoints, negation swaps them, multiplication takes the extreme endpoint products, nonnegative integer powers and reciprocals of positive intervals preserve inclusion. Every reciprocal in~\eqref{q:eq:RA}--\eqref{q:eq:RB} has base $Q\ge\tfrac14$, and every power base is nonnegative on the boxes. The checker is a small expression language whose evaluation is proved sound for every real point of the box; its rational endpoint computations are verified by kernel arithmetic, and separately proved polynomial identities equate the checked expressions with~\eqref{q:eq:RA}--\eqref{q:eq:RQ}. Appendix~\ref{q:app:certificate} lists the eighteen boxes and the certified enclosures. The inclusions establish the face signs and slab margins on the complete declared boxes.
\end{proof}

\subsection{Invariance, global existence and the concentration bounds}
\begin{proposition}\label{q:prop:invariance}
Assume~\eqref{q:eq:parameters}. Every positive initial state in the preimage of $\calO$ has a global positive solution of~\eqref{q:eq:currents}; every such solution stays in the preimage of $\calO$ for all $t\ge0$ and satisfies~\eqref{q:eq:sharp-bounds}.
\end{proposition}

\begin{proof}
On any time interval on which a positive solution exists, $(A,B,Q)$ is $C^1$ and obeys~\eqref{q:eq:three-fields}. Consider the six margins $A-3,\,5-A,\,B-1,\,3-B,\,Q-\tfrac14,\,1-Q$. At a time when all are nonnegative and one of them vanishes, Lemma~\ref{q:lem:corridor}(a) gives that margin a strictly positive derivative (using $p^2>0$, $Q^3>0$, $Q^2>0$); corner ties are included since each face statement holds on the closed face. A standard first-exit argument for closed boxes then shows that no margin can become negative, so the solution remains in the preimage of $\calO$. There, \eqref{q:eq:C-bound} and $A\in[3,5]$, $B\in[1,3]$, $Q\in[\tfrac14,1]$ give~\eqref{q:eq:sharp-bounds}, a compact subset of the open orthant. Local existence for the polynomial field together with this a priori compact bound yields continuation to all $t\ge0$ by the usual argument; the same reasoning applies to every solution with the stated initial data.
\end{proof}

\subsection{Sequential capture by reciprocal comparison}
\label{q:sec:capture}
The following comparison gives a deadline for permanent residence in the target interval.

\begin{lemma}[Slab entry]\label{q:lem:slab}
Let $f:[s,t]\to\R$ be $C^1$ with $f\ge L$ on $[s,t]$ and let $\delta>0$. Suppose $f'(\tau)\ge\delta$ whenever $f(\tau)\le l$. If $t-s\ge(l-L)/\delta$ then $f(t)\ge l$. Symmetrically, if $f\le U$, $f'\le-\delta$ whenever $f\ge l$, and $t-s\ge(U-l)/\delta$, then $f(t)\le l$.
\end{lemma}

\begin{proof}
If $f(t)<l$, then $f\le l$ on all of $[s,t]$: otherwise take the last time $\tau_1<t$ with $f(\tau_1)\ge l$; just after $\tau_1$ we have $f<l$ and hence $f'\ge\delta>0$, so $f$ cannot drop below $f(\tau_1)\ge l$, a contradiction. Then $f'\ge\delta$ on $[s,t]$ and $f(t)\ge f(s)+\delta(t-s)\ge L+(l-L)=l$, again a contradiction. The second statement follows by replacing $f$ with $-f$.
\end{proof}

\begin{proposition}[Entry deadline]\label{q:prop:deadline}
Assume~\eqref{q:eq:parameters}, let $\lambda=p^2h^7$, and let $(x,y,z)$ be a solution from the preimage of $\calO$. Put
\begin{equation}\label{q:eq:phases}
 T_A=\frac{2}{p^2},\qquad T_B=T_A+\frac{32}{p^2h^3},\qquad T_Q=T_B+\frac{40}{13\lambda}.
\end{equation}
Then $A(t)\in[\tfrac72,\tfrac92]$ for $t\ge T_A$, $B(t)\in[\tfrac32,\tfrac52]$ for $t\ge T_B$, $Q(t)\in[\tfrac12,\tfrac34]$ for $t\ge T_Q$, and
\begin{equation}\label{q:eq:sequential-deadline}
 T_Q=\frac{2h^7+32h^4+40/13}{\lambda}\ \le\ \frac{31}{10}\,\lambda^{-1}\qquad(0<h\le\tfrac1{600}).
\end{equation}
\end{proposition}

\begin{proof}
Throughout, Proposition~\ref{q:prop:invariance} keeps $(A,B,Q)\in\calO$.

\emph{Phase $A$.} On $[0,T_A]$ apply Lemma~\ref{q:lem:slab} to $f=A$ with $L=3$, $l=\tfrac72$, $\delta=p^2/4$: whenever $A\le\tfrac72$, the entry slab of Lemma~\ref{q:lem:corridor}(c) gives $\dot A=p^2R_A\ge p^2/4$, and $(l-L)/\delta=2/p^2=T_A$. Hence $A(T_A)\ge\tfrac72$, and since the same inequality holds at later times whenever $A\le\tfrac72$, the first-exit argument of Lemma~\ref{q:lem:slab} keeps $A\ge\tfrac72$ for all $t\ge T_A$. The upper slab gives $A\le\tfrac92$ in the same way.

\emph{Phase $B$.} On $[T_A,T_B]$, $A$ is inner, so whenever $B\le\tfrac32$ we have $R_B\ge1$ and $\dot B=p^2h^3Q^3R_B\ge p^2h^3/64$ since $Q\ge\tfrac14$. With $L=1$, $l=\tfrac32$, $\delta=p^2h^3/64$ the deadline is $32/(p^2h^3)$. The upper slab is symmetric.

\emph{Phase $Q$ by reciprocal comparison.} On $[T_B,T_Q]$, $A$ and $B$ are inner. Put $f=1/Q$, which is $C^1$ with $f'=-\dot Q/Q^2=-\tfrac{13}{2}\lambda R_Q$ by~\eqref{q:eq:three-fields}; the factor $Q^2$ cancels exactly. Whenever $Q\le\tfrac12$, i.e.\ $f\ge2$, the slab gives $R_Q\ge\tfrac1{10}$ and hence $f'\le-\tfrac{13}{20}\lambda$. Since $Q\ge\tfrac14$ we have $f\le4$. Lemma~\ref{q:lem:slab} (second form) with $U=4$, $l=2$, $\delta=\tfrac{13}{20}\lambda$ gives $f\le2$, i.e.\ $Q\ge\tfrac12$, after $(4-2)/\delta=40/(13\lambda)$. Whenever $Q\ge\tfrac34$, i.e.\ $f\le\tfrac43$, we have $R_Q\le-\tfrac1{10}$ and $f'\ge\tfrac{13}{20}\lambda$; with $f\ge1$ the first form gives $f\ge\tfrac43$, i.e.\ $Q\le\tfrac34$, after $(\tfrac43-1)/\delta=20/(39\lambda)\le40/(13\lambda)$. Residence thereafter follows as in phase $A$.

Finally $T_Q\lambda=2h^7+32h^4+40/13$, and for $h\le\tfrac1{600}$ the first two terms are below $3\cdot10^{-10}$ while $40/13<3.0770$, so $T_Q\le3.1\lambda^{-1}$.
\end{proof}

Comparing $1/Q$ retains the exact cancellation of $Q^2$. A direct comparison of $Q$ using $Q^2\ge1/16$ on the slab would lose a factor of $16$ in the $Q$-phase estimate.

\subsection{The witness}
\begin{proposition}[Witness lower bound]\label{q:prop:witness}
Assume~\eqref{q:eq:parameters}. Let $(x,y,z)$ be any solution from a prepared state with $Q(0)=\tfrac14$ (for instance~\eqref{q:eq:witness}). If $Q(T)\ge\tfrac12$ for some $T\ge0$, then $T\ge\frac{400}{1313}\lambda^{-1}$.
\end{proposition}

\begin{proof}
On the preimage of $\calO$ the forward term of $R_Q$ is nonnegative and $b_3C^2\le\tfrac{101}{100}$ by~\eqref{q:eq:C-bound}, so
\[
 \dot Q=\tfrac{13}{2}\lambda Q^2R_Q\ \le\ \tfrac{13}{2}\cdot\tfrac{101}{100}\,\lambda\,Q^2=\tfrac{1313}{200}\,\lambda\,Q^2 .
\]
Hence $f=1/Q$ satisfies $f'=-\dot Q/Q^2\ge-\tfrac{1313}{200}\lambda$ for all $t\ge0$. Integrating from $f(0)=4$ gives $f(T)\ge4-\tfrac{1313}{200}\lambda T$. Target membership gives $Q(T)\ge\tfrac12$, i.e.\ $f(T)\le2$, so $\tfrac{1313}{200}\lambda T\ge2$ and $T\ge\tfrac{400}{1313}\lambda^{-1}$. The differential inequality holds throughout the trajectory, so the bound applies at every target time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q:thm:coupled}]
Global existence, outer invariance and~\eqref{q:eq:sharp-bounds} are Proposition~\ref{q:prop:invariance}; the deadline is Proposition~\ref{q:prop:deadline} together with~\eqref{q:eq:sequential-deadline}; the state~\eqref{q:eq:witness} is positive, has $(A,B,Q)(0)=(4,2,\tfrac14)\in\calO$, hence has a global solution, and Proposition~\ref{q:prop:witness} applies to it since the target requires $Q\ge\tfrac12$.
\end{proof}

\subsection{A numerical illustration}
Figure~\ref{q:fig:trajectory} shows the solution from~\eqref{q:eq:witness} at the corner $h=\tfrac1{600}$, $u=\tfrac1{20}$ with nominal prefactors, integrated with the stiff Radau method~\cite{HairerWanner1996} on the complete transformed system~\eqref{q:eq:three-fields} in the exact slow time $\tau=\lambda t$ (solver parameters are recorded in the reproducibility material). The first sampled time at which all three coordinates are inside $\calI$ is $\tau\approx0.358$, inside the certified window $[400/1313,\,31/10]\approx[0.3046,\,3.1]$. The fast coordinates $A,B$ settle on the $p^2$ and $p^2h^3$ clocks, invisible on the slow axis and shown on a logarithmic inset; the slow coordinate $Q$ rises monotonically here, although no such monotonicity is used in the proofs.

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{figures/recovery_trajectory.pdf}
\caption{Numerical illustration of the complete system~\eqref{q:eq:currents} at $h=1/600$, $u=1/20$, nominal prefactors, from the witness~\eqref{q:eq:witness}, plotted against the exact slow time $\tau=p^2h^7t$ (left) and on a logarithmic time axis for the fast coordinates (right). Grey bands are the outer intervals of $\calO$, green bands the target intervals of $\calI$. The dashed vertical line marks the first sampled time at which all three coordinates lie in $\calI$, $\tau\approx0.358$; the shaded region $\tau<400/1313$ is excluded for the witness by Proposition~\ref{q:prop:witness}, and the certified deadline $\tau=31/10$ lies beyond the plotted window. One slow unit is $4.03\times10^{27}$ seconds in the calibration of Section~\ref{q:sec:examples}.}
\label{q:fig:trajectory}
\end{figure}

\subsection{Global inventory clocks for arbitrary seeds}
\label{q:sec:global-clocks}
Theorem~\ref{q:thm:coupled} assumes a prepared seed. The inventory identity, however, carries information on the whole positive orthant, because positivity alone gives
\begin{equation}\label{q:eq:orthant-bounds}
 z\le\tfrac12W,\qquad x\le\tfrac16W,\qquad y\le\tfrac15W\qquad\text{for every positive state}.
\end{equation}
Dropping the nonnegative term of the appropriate sign in $\dot W=-13J_3=-13a_3x^2y+13b_3ph^6z^2$ and inserting~\eqref{q:eq:orthant-bounds} gives the two-sided differential inequality
\begin{equation}\label{q:eq:W-inequality}
 -\tfrac{13}{180}\,a_3\,W^3\ \le\ \dot W\ \le\ \tfrac{13}{4}\,b_3ph^6\,W^2 ,
\end{equation}
valid along every positive solution at every time.

\begin{theorem}[Global inventory clocks]\label{q:thm:global-clocks}
Assume~\eqref{q:eq:parameters}. Every positive initial state has a global positive solution of~\eqref{q:eq:currents}, and every global positive solution satisfies, for all $T\ge0$,
\begin{align}
 T&\ \ge\ \frac{4}{13\,b_3\,ph^6}\Big(\frac1{W(0)}-\frac1{W(T)}\Big)
 &&\text{(restoration clock)},\label{q:eq:restoration-clock}\\
 T&\ \ge\ \frac{90}{13\,a_3}\Big(\frac1{W(T)^2}-\frac1{W(0)^2}\Big)
 &&\text{(depletion clock)}.\label{q:eq:depletion-clock}
\end{align}
In particular, any positive solution that raises its inventory from $W_0$ to $W_1>W_0$ needs time at least $\frac{4}{13b_3ph^6}(W_0^{-1}-W_1^{-1})$, and any solution that lowers it from $W_0$ to $W_1<W_0$ needs at least $\frac{90}{13a_3}(W_1^{-2}-W_0^{-2})$, whatever the shape coordinates $A,B$ do.
\end{theorem}

\begin{proof}
Global existence from every positive seed follows from Theorem~\ref{u:thm:main} applied to the weakly reversible network~\eqref{q:eq:reactions} with fixed positive rates. For~\eqref{q:eq:restoration-clock}, $f=1/W$ is $C^1$ with $f'=-\dot W/W^2\ge-\tfrac{13}{4}b_3ph^6$ by~\eqref{q:eq:W-inequality}; integrating, $f(0)-f(T)\le\tfrac{13}{4}b_3ph^6\,T$. For~\eqref{q:eq:depletion-clock}, $g=1/W^2$ has $g'=-2\dot W/W^3\le\tfrac{13}{90}a_3$, so $g(T)-g(0)\le\tfrac{13}{90}a_3T$. Neither bound uses monotonicity of $W$, so both hold at every time, not only at first passage.
\end{proof}

The restoration clock with $W(0)=\tfrac{ph}2$ and $W(T)\ge ph$ gives $T\ge\frac{4}{13b_3}\lambda^{-1}\ge\frac{400}{1313}\lambda^{-1}$: Proposition~\ref{q:prop:witness} is the special case of Theorem~\ref{q:thm:global-clocks} at the witness, and the prepared basin was never needed for the lower bound. The depletion clock quantifies the opposite transient: from a macroscopic seed such as $x=y=z=1$ ($W=13$), reaching the corridor inventory $W\le ph$ needs at least $\frac{90}{13a_3}\big((ph)^{-2}-13^{-2}\big)\approx6.9\,(ph)^{-2}$ time units at nominal $a_3$, which is $h^{5}$ times the restoration scale $\lambda^{-1}$: collapse of a surplus is governed by the forward reaction $2X+Y\to2Z$ and is at least $(ph)^{-2}$ slow, while rebuilding a deficit is $(p^2h^7)^{-1}$ slow. What the theorem does not give is an upper bound on the time for an arbitrary seed to enter the sharp corridor; see Section~\ref{q:sec:discussion}.

\section{Corollaries and the inventory mechanism}
\label{q:sec:corollaries}

\subsection{Common clocks}
\begin{corollary}[Exact common-clock transport]\label{q:cor:clock}
For autonomous mass action and $b>0$, $\tilde x$ is a global forward solution for rates $\tilde k$ if and only if $x(t)=\tilde x(bt)$ is a global forward solution for rates $k_e=b\tilde k_e$ from the same initial state. Phase-space paths, invariant sets and residence statements correspond exactly; all times are divided by $b$.
\end{corollary}

\begin{proof}
$f_{b\tilde k}=bf_{\tilde k}$, and the chain rule gives $\dot x(t)=b\dot{\tilde x}(bt)=bf_{\tilde k}(\tilde x(bt))=f_{b\tilde k}(x(t))$; the converse uses $b^{-1}$.
\end{proof}

This is why~\eqref{q:eq:general-bound} depends only on the spread $\Delta$: a common factor $\eps^{a_-}$ leaves concentration geometry unchanged and multiplies all times by $\eps^{-a_-}$. Different exponent assignments with the same spread can nevertheless have different sharp species scales, as the coupled network shows.

\subsection{A continuous reverse-exponent family}
Let $\tfrac12<\gamma<\tfrac72$ and set
\begin{equation}\label{q:eq:gamma-path}
 p=\eps^{1/2},\qquad h=\eps^{(2\gamma-1)/12},\qquad u=\eps^{(7-2\gamma)/12},
\end{equation}
so that $p=uh$, $p^2=\eps$ and $ph^6=\eps^\gamma$: the reverse rates on pairs $1,2,4$ are proportional to $\eps$ and pair $3$ has reverse exponent $\gamma$.

\begin{corollary}[Certified exponent family]\label{q:cor:gamma}
Define
\begin{equation}\label{q:eq:improved-cutoff}
 \eps_{\max}(\gamma)=\min\big\{600^{-12/(2\gamma-1)},\ 20^{-12/(7-2\gamma)}\big\}.
\end{equation}
For $0<\eps\le\eps_{\max}(\gamma)$ and all admitted prefactors, Theorem~\ref{q:thm:coupled} applies to~\eqref{q:eq:gamma-path}. Along every prepared trajectory,
\begin{equation}\label{q:eq:gamma-orders}
 x\asymp\eps^{(2\gamma+1)/4},\qquad y\asymp\eps^{(\gamma+1)/3},\qquad z\asymp\eps^{(2\gamma+5)/12},
\end{equation}
with the explicit constants of~\eqref{q:eq:sharp-bounds}; every prepared start recovers by $\tfrac{31}{10}\eps^{-(14\gamma+5)/12}$ and the witness needs at least $\tfrac{400}{1313}\eps^{-(14\gamma+5)/12}$.
\end{corollary}

\begin{proof}
$h\le\tfrac1{600}$ and $u\le\tfrac1{20}$ are exactly the two real-power inequalities in~\eqref{q:eq:improved-cutoff}, and $ph^3=\eps^{(2\gamma+1)/4}$, $ph^2=\eps^{(\gamma+1)/3}$, $ph=\eps^{(2\gamma+5)/12}$, $p^2h^7=\eps^{(14\gamma+5)/12}$ by exponent arithmetic. Substitute into Theorem~\ref{q:thm:coupled}.
\end{proof}

The symmetric reference sub-rectangle $h,u\le10^{-3}$ corresponds to the cutoff
\begin{equation}\label{q:eq:original-cutoff}
 \eps\le10^{-36/\min\{2\gamma-1,\,7-2\gamma\}};
\end{equation}
at $\gamma=1$ it gives $10^{-36}$, while~\eqref{q:eq:improved-cutoff} gives $600^{-12}\approx4.59\times10^{-34}$. At $\gamma=2$ the concentration exponents are $\tfrac54,1,\tfrac34$ and the recovery exponent $\tfrac{11}4$. The endpoints $\gamma=\tfrac12$ and $\tfrac72$ are not covered: there one of $h,u$ stops tending to zero. Figure~\ref{q:fig:exponents} displays the exponent laws and the cutoffs.

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{figures/exponent_family.pdf}
\caption{Left: exponent laws~\eqref{q:eq:gamma-orders} and the recovery exponent along the family~\eqref{q:eq:gamma-path}. Right: the certified cutoff $\log_{10}\eps_{\max}(\gamma)$ for the admitted rectangle (solid) and the symmetric reference sub-rectangle (dashed). The marked point is the corner $\gamma_*$ of Proposition~\ref{q:prop:corner}, where the two branches of~\eqref{q:eq:improved-cutoff} balance and $\eps_{\max}$ attains its largest value $1/144{,}000{,}000$.}
\label{q:fig:exponents}
\end{figure}

\begin{proposition}[Best corner of the certificate]\label{q:prop:corner}
Over the rectangle~\eqref{q:eq:parameters}, $p=uh\le\tfrac1{12000}$, so the baseline reverse parameter satisfies $\eps=p^2\le\tfrac1{144{,}000{,}000}\approx6.94\times10^{-9}$. The family~\eqref{q:eq:gamma-path} reaches this corner exactly when
\begin{equation}\label{q:eq:gamma-star}
 \gamma_*=\frac12+\frac{3\ln600}{\ln12000}\approx2.5432 ,
\end{equation}
which maximises $\eps_{\max}(\gamma)$. For fixed $p\le\tfrac1{12000}$ the admissible $h$ range is $[20p,\tfrac1{600}]$, and $\lambda=p^2h^7$ is increasing in $h$ and in $p$, so the fastest certified recovery scale over the whole rectangle is attained at $h=\tfrac1{600}$, $u=\tfrac1{20}$:
\begin{equation}\label{q:eq:corner-scale}
 \lambda^{-1}=12000^2\cdot600^7=4.0310784\times10^{27}.
\end{equation}
\end{proposition}

\begin{proof}
The two branches of~\eqref{q:eq:improved-cutoff} are respectively increasing and decreasing in $\gamma$ and balance when $(7-2\gamma)\ln600=(2\gamma-1)\ln20$, i.e.\ at~\eqref{q:eq:gamma-star}; substituting $h=\tfrac1{600}$, $p=\tfrac1{12000}$ into~\eqref{q:eq:gamma-path} gives the same value. The remaining statements are monotonicity of $p^2h^7$ in each variable.
\end{proof}

Figure~\ref{q:fig:rectangle} shows $\log_{10}\lambda^{-1}$ over the rectangle together with two family paths. The corner minimises the certified recovery scale over this rectangle. Enlarging the rectangle requires new face and entry estimates (Section~\ref{q:sec:discussion}).

\begin{figure}[tb]
\centering
\includegraphics[width=.55\linewidth]{figures/parameter_rectangle.pdf}
\caption{The certified recovery scale $\log_{10}(p^2h^7)^{-1}$ over the admitted rectangle (logarithmic axes). Dotted: the family path $\gamma=2$. Solid: the path $\gamma_*\approx2.543$, which passes through the corner $(h,u)=(1/600,1/20)$ (dot), the point of fastest certified recovery.}
\label{q:fig:rectangle}
\end{figure}

\subsection{Scale identities and necessary reaction extent}
\begin{corollary}[Preparation--recovery trade-off]\label{q:cor:tradeoff}
With the preparation scales $s_x=ph^3$, $s_y=ph^2$, $s_z=ph$,
\begin{equation}\label{q:eq:tradeoff}
 s_y^2=s_xs_z,\qquad \lambda^{-1}=\frac{s_y}{s_x^3}=\frac{s_z^3}{s_y^5}.
\end{equation}
Hence the witness lower bound and the universal prepared deadline are $\tfrac{400}{1313}s_y/s_x^3$ and $\tfrac{31}{10}s_y/s_x^3$.
\end{corollary}

\begin{proof}
Substitute and cancel positive powers of $p$ and $h$.
\end{proof}

These dimensionless preparation-scale identities explain why extreme separation of concentration scales in this family is accompanied by slow recovery.

\begin{corollary}[Necessary cumulative reverse extent]\label{q:cor:extent}
For any solution from~\eqref{q:eq:witness} and any $T\ge0$ at which it is in the target,
\begin{equation}\label{q:eq:extent}
 -\int_0^TJ_3(t)\dd t=\frac{W(T)-W(0)}{13}\ \ge\ \frac{ph}{26},\qquad \int_0^Tb_3ph^6z(t)^2\dd t\ \ge\ \frac{ph}{26}.
\end{equation}
\end{corollary}

\begin{proof}
Integrate~\eqref{q:eq:neutral}; $W=2phQ$ rises from $\tfrac{ph}2$ to at least $ph$. Since $-J_3=b_3ph^6z^2-a_3x^2y\le b_3ph^6z^2$, the second bound follows.
\end{proof}

\subsection{A general inventory-bottleneck principle}
\label{q:sec:bottleneck}
The witness argument is an instance of a general principle that uses stoichiometry and kinetics rather than the reaction graph alone. Write a mass-action system as $\dot x=\sum_e\nu_ev_e(x)$ with $v_e\ge0$, each direction of a reversible pair counted separately.

\begin{proposition}[Inventory bottleneck, constant capacity]\label{q:prop:bottleneck}
Partition the reactions into a fast set $F$ and a remainder $R$, and let $\ell\in\R^d$ satisfy $\ell\cdot\nu_e=0$ for all $e\in F$. Put $U=\ell\cdot x$. Suppose that, up to the target time $T$, the trajectory stays in a region $\calD$ on which
\[
 \sum_{e\in R}(\ell\cdot\nu_e)_+\,v_e(x)\le M .
\]
If reaching the target requires $U(T)\ge U(0)+\Delta U$ with $\Delta U>0$, then $T\ge\Delta U/M$ when $M>0$, and the target is unreachable along such a trajectory when $M=0$.
\end{proposition}

\begin{proof}
$\dot U=\sum_{e\in R}(\ell\cdot\nu_e)v_e\le\sum_{e\in R}(\ell\cdot\nu_e)_+v_e\le M$ on $\calD$; integrate.
\end{proof}

\begin{proposition}[Inventory bottleneck, state-dependent capacity]\label{q:prop:bottleneck-state}
In the setting of Proposition~\ref{q:prop:bottleneck} suppose instead that $\dot U\le g(U)$ on $\calD$ for a continuous $g>0$ on an interval containing $[U(0),U_{\rm target}]$ and all values taken by $U$ before $T$. Then
\begin{equation}\label{q:eq:state-capacity}
 T\ \ge\ \int_{U(0)}^{U_{\rm target}}\frac{\dd s}{g(s)} .
\end{equation}
\end{proposition}

\begin{proof}
Let $\Phi'=1/g$; then $(\Phi\circ U)'=\dot U/g(U)\le1$, so $\Phi(U(T))-\Phi(U(0))\le T$, and $\Phi$ is increasing.
\end{proof}

\begin{corollary}[Explicit $\eps$-scaling]\label{q:cor:scaling}
In the setting of Proposition~\ref{q:prop:bottleneck}, suppose every reaction $e\in R$ with $\ell\cdot\nu_e>0$ has rate $k_e=\bar k_e\eps^{a_e}$ with $a_e\ge a$ and $\bar k_e\le\kappa_+$, and that $x^{y_e}\le m_e$ on $\calD$. Then any target requiring $U$ to rise by $\Delta U>0$ satisfies
\begin{equation}\label{q:eq:scaling}
 T\ \ge\ \frac{\Delta U}{\kappa_+\sum_{e\in R,\ \ell\cdot\nu_e>0}(\ell\cdot\nu_e)\,m_e}\ \eps^{-a}\ =\ \Omega(\eps^{-a}),
\end{equation}
uniformly over the admitted prefactors. In the general setting of Theorem~\ref{q:thm:general}, after the entry time the trajectory lies in the box~\eqref{q:eq:general-bound}, so $m_e=(\alpha^{-1/2}\eps^{-\Delta/(2H)})^{|y_e|}$ is admissible and~\eqref{q:eq:scaling} holds from that time on.
\end{corollary}

\begin{proof}
$\dot U\le\sum(\ell\cdot\nu_e)_+k_ex^{y_e}\le\eps^a\kappa_+\sum(\ell\cdot\nu_e)_+m_e=:C\eps^a$ on $\calD$, and Proposition~\ref{q:prop:bottleneck} with $M=C\eps^a$ gives $T\ge(\Delta U/C)\eps^{-a}$.
\end{proof}

This is the universal form of the slow-channel obstruction: it uses a left null vector of the fast reaction vectors, the slow rate scalings and a region bound. It is one-sided; a matching upper bound requires network-specific progress estimates, which is what Theorem~\ref{q:thm:coupled} supplies for~\eqref{q:eq:reactions}. For the coupled network take $\ell=(6,5,2)$, $F$ the six directed reactions of pairs $1,2,4$, and $R$ the two directions of pair $3$. The only positive contribution to $\dot W$ is $13\,b_3ph^6z^2$, and on the preimage of $\calO$ we have $z=phQC\le phQ=W/2$, so $\dot W\le g(W):=\tfrac{13}{4}b_3ph^6W^2$. For the witness $W$ must rise from $\tfrac{ph}{2}$ to $ph$, and~\eqref{q:eq:state-capacity} gives
\[
 T\ \ge\ \frac{4}{13\,b_3\,ph^6}\Big(\frac{2}{ph}-\frac1{ph}\Big)=\frac{4}{13\,b_3}\,\lambda^{-1}\ \ge\ \frac{400}{1313}\,\lambda^{-1},
\]
which is Proposition~\ref{q:prop:witness} and, since~\eqref{q:eq:orthant-bounds} needs no basin, Theorem~\ref{q:thm:global-clocks}: the reciprocal comparison \emph{is} the state-dependent capacity bound for $g(W)\propto W^2$. The constant-capacity version with $z\le ph$ gives the weaker $T\ge\lambda^{-1}/(26\cdot\tfrac{101}{100})$, and Corollary~\ref{q:cor:scaling} with $a=\gamma$ along the family~\eqref{q:eq:gamma-path} gives the recovery exponent up to the region-dependent prefactor. A matching upper deadline additionally uses forward progress ($R_Q\ge\tfrac1{10}$ on the slab) and invariance of the comparison region.

Fast-subsystem conservation laws as slow variables have an established literature; see~\cite{Desoeuvres2024} for approximate conservation laws and reduction, and~\cite{Fenichel1979} for the geometric theory. The propositions above are elementary; their value is that they turn such an inventory into an explicit, regionally justified lower bound on recovery time. The productive search pattern for related mechanisms is: candidate fast subnetwork $\to$ exact left null vector $\ell$ $\to$ regional bound on the increasing slow fluxes $\to$ lower time bound $\to$ a separate progress mechanism for an upper bound. The reaction graph alone does not determine $\ell$, the flux bound or a useful region.

\section{Stochastic remarks}
\label{q:sec:stochastic}
Consider the standard stochastic mass-action model of~\eqref{q:eq:reactions}, a continuous-time Markov chain on molecule counts $n=(n_X,n_Y,n_Z)\in\N^3$ with combinatorial propensities~\cite{Kurtz1972,Gillespie1977,AndersonKurtz2015}, in which every one of the eight directed reactions has a positive rate constant.

\begin{proposition}[No jump into an absorbing state]\label{q:prop:absorbing}
\begin{enumerate}[label=(\alph*)]
\item For any reversible network with all rate constants positive, no reaction event can lead from a state in which some reaction is enabled to a state in which no reaction is enabled.
\item For~\eqref{q:eq:reactions} the absorbing count states are exactly $(0,0,0)$, $(0,1,0)$, $(0,0,1)$ and $(0,1,1)$, and none of them is reachable from any other state.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A jump consuming the complex $y$ and producing $y'$ leaves a state containing at least $y'$ molecules of the product complex, so the reverse reaction $y'\to y$, which has positive rate, is enabled at the destination. (b) $n_X\ge1$ enables $X\to3Z$; $n_Y\ge2$ enables $2Y\to X+2Z$; $n_Z\ge2$ enables $2Z\to2X+Y$. If none holds then $n_X=0$, $n_Y\le1$, $n_Z\le1$, and inspection shows that none of the eight reactions is enabled. Unreachability is (a).
\end{proof}

Individual species counts can reach zero and return: for instance, $n_X=0$ is left by $3Z\to X$. Species absence, loss of a functional threshold and absorption are therefore distinct events. Recurrence and stationary distributions for this four-linkage-class network require a separate analysis; the single-linkage-class results of~\cite{AndersonCappellettiKim2019} provide related context.

The deterministic identity~\eqref{q:eq:neutral} has an exact discrete counterpart. Let $N_3^{+}(t)$ and $N_3^{-}(t)$ count the forward and reverse events of pair $3$ and put $W_n=6n_X+5n_Y+2n_Z$. Before any explosion,
\begin{equation}\label{q:eq:discrete-inventory}
 W_n(t)=W_n(0)+13\big(N_3^-(t)-N_3^+(t)\big),
\end{equation}
so $W_n\bmod13$ is invariant, and a target requiring $W_n$ to rise by at least $L$ requires at least $m=\lceil L/13\rceil$ reverse events of pair $3$.

The reverse propensity of pair $3$ is $\lambda_3^-(n)=\kappa\,n_Z(n_Z-1)$ with $\kappa=b_3ph^6/(VN_{\!A})$ in the units of Section~\ref{q:sec:examples}, and $2n_Z\le W_n$ for every count state. Hence $\lambda_3^-\le\tfrac{\kappa}{4}W_n^2$ everywhere, which is the discrete form of~\eqref{q:eq:W-inequality}. This turns the inventory bottleneck into a pathwise statement with no localisation.

\begin{proposition}[Pure-birth comparison]\label{q:prop:birth}
Let $W_0=W_n(0)$ and let $T$ be any random time at which $W_n(T)\ge W_0+13m$ for an integer $m\ge1$ (with $T=\infty$ if this never happens before explosion). Put $g_k=\tfrac{\kappa}{4}(W_0+13k)^2$. Then there are i.i.d.\ unit exponential random variables $E_0,\dots,E_{m-1}$ with
\begin{equation}\label{q:eq:birth-pathwise}
 T\ \ge\ \sum_{k=0}^{m-1}\frac{E_k}{g_k}\qquad\text{pathwise}.
\end{equation}
Consequently
\begin{equation}\label{q:eq:birth-moments}
 \mathbb E[T]\ \ge\ \sum_{k=0}^{m-1}\frac1{g_k}\ \ge\ \frac{4}{13\kappa}\Big(\frac1{W_0}-\frac1{W_0+13m}\Big),\qquad
 \Pr\{T\le t\}\ \le\ e^{\theta t}\prod_{k=0}^{m-1}\Big(1+\frac\theta{g_k}\Big)^{-1}\quad(\theta>0),
\end{equation}
and the lower bound in~\eqref{q:eq:birth-pathwise} has variance $\sum_kg_k^{-2}$.
\end{proposition}

\begin{proof}
By the random time-change representation~\cite{Kurtz1972,AndersonKurtz2015}, $N_3^-(t)=Y\big(\int_0^t\lambda_3^-(n(s))\dd s\big)$ for a unit-rate Poisson process $Y$, up to explosion. Let $\sigma_k$ be the time of the $k$-th reverse pair-$3$ event and $E_k$ the $k$-th interarrival time of $Y$, so the $E_k$ are i.i.d.\ unit exponentials. Forward pair-$3$ events lower $W_n$ and all other events preserve it, so $W_n(s)\le W_0+13N_3^-(s)$ by~\eqref{q:eq:discrete-inventory}; on $(\sigma_k,\sigma_{k+1}]$ we have $N_3^-=k$ and therefore $\lambda_3^-\le\tfrac\kappa4(W_0+13k)^2=g_k$. Hence $E_k=\int_{\sigma_k}^{\sigma_{k+1}}\lambda_3^-\le g_k(\sigma_{k+1}-\sigma_k)$. Reaching $W_n\ge W_0+13m$ requires $N_3^-\ge m$, so $T\ge\sigma_m=\sum_{k<m}(\sigma_{k+1}-\sigma_k)\ge\sum_{k<m}E_k/g_k$. The expectation, the integral comparison $\sum_{k<m}(W_0+13k)^{-2}\ge\int_0^m(W_0+13s)^{-2}\dd s$, the variance and the Chernoff bound $\Pr\{S\le t\}\le e^{\theta t}\mathbb E e^{-\theta S}$ follow from independence.
\end{proof}

Writing $W_n=WVN_{\!A}$ and $\kappa=b_3ph^6/(VN_{\!A})$, the mean bound in~\eqref{q:eq:birth-moments} is exactly the deterministic restoration clock~\eqref{q:eq:restoration-clock}, up to the discreteness correction $W_0+13m$ versus $W_1$: the deterministic clock is the expectation of a pathwise stochastic lower bound. At the corner of Section~\ref{q:sec:examples} ($V=1\,\mathrm L$), $W_0=4.18\times10^{16}$ counts, $m=3.2\times10^{15}$, and the bound has mean $1.228\times10^{27}\,\mathrm s$ with relative standard deviation $1.9\times10^{-8}$; the stochastic recovery time is at least this, essentially deterministically. At the reference endpoint $\eps=10^{-36}$, where the deterministic $X$ concentration corresponds to $0.003$ molecules, the inventory sits almost entirely in $Z$: $W_0\approx301$ counts, $m=24$, mean bound $3.2\times10^{56}\,\mathrm s$ with relative standard deviation $0.22$. The bottleneck therefore survives the breakdown of the deterministic description; what changes at low counts is the width of the distribution, not the order of the delay. The comparison is global up to explosion and uses only the inventory itself.

For completeness, a localised Poisson bound also holds: if the reverse propensity is at most $\Lambda$ on a finite set $\calD$ of count states, then $\Pr\{T_{\rm target}\le t,\ T_{\rm target}\le\tau_{\rm exit}\}\le\Pr\{\mathrm{Poisson}(\Lambda t)\ge m\}$. It is weaker than Proposition~\ref{q:prop:birth}: at the corner, bounding $n_Z$ by its outer-box maximum gives $m/\Lambda\approx1.5\times10^{26}\,\mathrm s$, a factor eight below the birth-chain mean, because it ignores that the propensity is smallest exactly when the deficit is largest.

\section{Dimensional calibration and operational limitations}
\label{q:sec:examples}
Fix a concentration unit $C_0$, a time unit $\tau_0$ and a volume $V$, independently of the parameters. If $\hat k$ is a dimensionless rate constant for a source of molecularity $|y|$, then
\begin{equation}\label{q:eq:dimensional}
 k_{\rm dim}=\frac{\hat kC_0^{1-|y|}}{\tau_0},\qquad c_i=C_0x_i,\qquad t_{\rm dim}=\tau_0t,\qquad N_i=c_iVN_{\!A},
\end{equation}
with $N_{\!A}=6.02214076\times10^{23}\,\mathrm{mol^{-1}}$ exactly~\cite{BIPM2019}. All forward sources in~\eqref{q:eq:reactions} are cubic; the reverse sources of pairs $1$--$3$ are quadratic and that of pair $4$ is linear. Take $C_0=1\,\mathrm{mol\,L^{-1}}$, $\tau_0=1\,\mathrm s$, $V=1\,\mathrm L$ and the corner $h=\tfrac1{600}$, $u=\tfrac1{20}$ ($p=\tfrac1{12000}$) with nominal prefactors. The forward constants are $1,1,1,4\ \mathrm{L^2mol^{-2}s^{-1}}$; the reverse constants are $6.944\times10^{-9}\ \mathrm{L\,mol^{-1}s^{-1}}$ for pairs $1$ and $2$, $1.786\times10^{-21}\ \mathrm{L\,mol^{-1}s^{-1}}$ for pair $3$ and $6.944\times10^{-9}\ \mathrm{s^{-1}}$ for pair $4$. The certified all-time bounds, rounded outward, are
\begin{center}
\begin{tabular}{lrrr}
\toprule
species & lower bound (mol/L) & upper bound (mol/L) & upper count in $1\,\mathrm L$\\
\midrule
$X$ & $1.8084\times10^{-14}$ & $1.9291\times10^{-12}$ & $1.1617\times10^{12}$\\
$Y$ & $1.4467\times10^{-11}$ & $6.9445\times10^{-10}$ & $4.1821\times10^{14}$\\
$Z$ & $1.7361\times10^{-8}$ & $1.3889\times10^{-7}$ & $8.3641\times10^{16}$\\
\bottomrule
\end{tabular}
\end{center}
and the certified recovery window is
\[
 1.2281\times10^{27}\,\mathrm s\ \le\ T_{\rm witness},\qquad T_{\rm all}\ \le\ 1.2497\times10^{28}\,\mathrm s .
\]
Copy numbers are macroscopic, yet the certified recovery time exceeds the age of the universe by nine orders of magnitude.

Other admissible points have the opposite limitation. On the reference path $\gamma=1$ at the symmetric reference endpoint $\eps=10^{-36}$, the upper bound for $X$ is $5\times10^{-27}\,\mathrm{mol/L}$, fewer than $0.004$ expected molecules in one litre, with $3.05\times10^{56}\,\mathrm s\le T_{\rm witness}$ and $T_{\rm all}\le3.1\times10^{57}\,\mathrm s$; at the admitted-rectangle endpoint $\eps=600^{-12}$ the $X$ upper count is still below $0.30$, with $1.86\times10^{52}\,\mathrm s\le T_{\rm witness}$ and $T_{\rm all}\le1.89\times10^{53}\,\mathrm s$. These expected counts lie below one molecule, outside the macroscopic regime of a deterministic concentration description.

There is also a thermodynamic distinction. With $r_i$ the forward-to-reverse ratio of pair $i$ on the reference path, the rate ratio around the independent cycle formed by pairs $1$, $2$ and $4$ is
\begin{equation}\label{q:eq:cycle-ratio}
 \frac{r_1r_2}{r_4}=\frac1{4\eps},
\end{equation}
whose logarithm is about $81.5$ at $\eps=10^{-36}$ and $17.4$ at the corner. Graph reversibility therefore does not imply equilibrium thermodynamic reversibility; reading such a cycle logarithm as an affinity or chemical work~\cite{Schnakenberg1976} requires a thermodynamically specified reservoir realisation that this three-species effective model does not supply. For practitioners the model-specific conclusion is: adding tiny reverse reactions can restore mathematical permanence while the certified concentrations or recovery times remain operationally unacceptable. The resulting diagnostic is to identify nearly conserved inventories, bound their replenishment capacity, compare with the operating horizon and check copy numbers.

\section{Discussion and open problems}
\label{q:sec:discussion}
Weak reversibility protects against concentration loss quantitatively as rates degenerate, but concentration geometry, preparation and recovery obey different laws. The general bound is governed by the exponent spread and an existence constant $H$. In the coupled network the preparation scales obey exact algebraic relations, the slow reverse reaction must supply a definite cumulative inventory restoration, and the state-dependent capacity bound reproduces the certified witness constant exactly. These facts explain the recovery exponent $(14\gamma+5)/12$ without any convergence or equilibrium argument.

\begin{enumerate}[label=(O\arabic*)]
\item \emph{Whole-class capture.} Theorem~\ref{q:thm:coupled} is restricted to the prepared basin. Theorem~\ref{q:thm:global-clocks} removes the basin hypothesis from the \emph{lower} bounds: from any positive seed, restoring a deficit costs at least the restoration clock and shedding a surplus at least the depletion clock. The general theorem absorbs every positive seed into a reciprocal box, but neither result gives a seed-independent deadline for entering the sharp corridor. A capture theorem would need to control $A$ and $B$ before corridor entry; the inventory identity alone does not, since $\dot Q$ depends on $A^2BQ^6$ and the identity gives no bound on $A,B$.
\item \emph{Limiting scaled entry time.} Matching powers do not give a limit for $\lambda T_{\rm entry}$ as $h,u\to0$. A promising route is a reduced slow equation after fast-layer control, with a quantified residual.
\item \emph{Optimal constants.} The certified window $[0.3046,3.1]$ leaves room for sharper constants. Subdividing the entry slabs would sharpen the $A$ and $B$ phases, which are negligible here, and the $Q$ phase through a better bound on $R_Q$ along the actual corridor.
\item \emph{Larger rectangles.} At $h\le\tfrac1{500}$ with $u\le10^{-3}$ only the sufficient lower $A$ entry margin falls slightly below $\tfrac14$ (a failure of the estimate, not a counterexample), and at $u\le\tfrac1{10}$ the term $-2b_2uB^2/Q$ pushes the lower $B$ entry margin below $1$. There is also a genuine adverse face: at $h=\tfrac1{100}$, $u=\tfrac1{20}$, $(A,B,Q)=(\tfrac72,\tfrac52,\tfrac34)$, $a_i=b_1=b_2=b_3=1$, $K=\tfrac{99}{25}$, $b_4=\tfrac{101}{100}$ the exact value of $R_A$ is negative, so the inner box of~\eqref{q:eq:regions} is not invariant there; the mechanism is $KC^3-b_4A$, where inventory stored in $Y$ reduces $C$ and weakens the cubic restoring source. Enlarging $h$ substantially requires different boxes, not merely more interval subdivision.
\item \emph{Effective affine data and network-specific clocks.} The barrier delays of Part~\ref{part:uniform} depend on the finite affine data. Section~\ref{q:sec:effective-H} identifies the limiting choices that prevent their numerical extraction in the construction used here. Explicit slopes and activity thresholds, a worked $H$ for a small network, or bounds in terms of the complexes would make Theorem~\ref{q:thm:general} numerically usable. Direct network structure can also yield sharper recovery constants, as the staged scalar example shows.
\item \emph{A general staged-recovery principle.} In Section~\ref{u:sec:example}, a recovered component accelerates the guaranteed recovery of the components it drives. A general result should specify the dependency order and the clock inequalities needed to propagate these improved bounds through a network.
\item \emph{Periodic entrainment.} Corollary~\ref{u:cor:periodic} gives periodic operation under periodic rate histories. Conditions for stability, uniqueness and entrainment of that periodic regime, including state-dependent feedback under the hypotheses of Section~\ref{u:sec:consequences}, remain to be determined.
\item \emph{Stochastic viability.} Proposition~\ref{q:prop:birth} bounds the stochastic recovery time from below, pathwise, with no localisation. Matching stochastic upper bounds, positive recurrence, the time spent below functional thresholds and the full distribution of inventory events for this four-linkage-class network are open.
\end{enumerate}

\section{Formal evidence and reproducibility}\label{sec:formal}
The conventional arguments above are supported by two separate registered Lean developments. They retain their own module names, dependencies and proof interfaces; consolidation of the exposition does not create a new compared formal theorem. Both registered projects pin Lean \lean{v4.35.0-rc2} and Mathlib revision \lean{065356127b1dc0016f66b7283ce0ce2c4055aa55}. Their permitted axioms are \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. References to earlier Lean~4.30.0 research receipts identify historical checks rather than the environment of these registrations.

\subsection{Registered endotactic permanence}
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-09-000015&version=1}{PALOMAR-2026-10-09-000015, version~1} records the source commit \href{https://github.com/mmislan/palomar-endotactic-permanence/tree/c72c945264565397ecc3eee779e6bd5f3f3a061d}{revision \texttt{c72c94526456}}. The selected declarations, in namespace \lean{EndotacticSubmission}, are \lean{uniform_permanence} and \lean{continuous_dependence}.

The compared permanence statement allows arbitrary signed real source and target coordinates and evaluates the exponential-log monomials on positive states. It tests ordinary endotacticity in every real direction, admits almost-everywhere measurable histories bounded almost everywhere in a fixed positive rate box, and selects the compact convex invariant target before the initial compact set and history. The common entry deadline precedes the initial point and history. A global locally absolutely continuous solution with the almost-everywhere ODE is constructed, and uniqueness is among positive Carath\'eodory competitors. The statement thus supports the nonnegative real-complex scope of Theorem~\ref{u:thm:main}, as well as the compact-initial uniformity. The continuous-dependence statement supports Proposition~\ref{u:prop:dependence} for a common history on a compact positive region.

The periodic-forcing and equilibrium corollaries and the state-feedback extension retain the conventional proofs given here. For the first three-species example, historical Lean receipts establish the clocked comparison, inverse-square transformation, two-stage clock estimates and rational roundings. The reaction classification, invariant-box checks, clock identification and Riccati comparison retain their conventional status. Registration of the general theorem is not a claim that all example-specific arguments were selected for independent comparison.

\paragraph{Scalar-clock evidence for the first example.}
The steps of the proof of Theorem~\ref{u:thm:staged} after the clocks and the
inverse-square transformation are formalized as one Lean theorem,
\lean{staged_coordinate_recovery} (Section~\ref{sec:formal}): given an absolutely
continuous coordinate $u$ with values in $[1/10,10]$, an absolutely continuous
clock $\sigma$ with $\sigma(0)=0$ and $\sigma'\ge0$, coefficients with
$k_+\ge1/2$, $k_-\le2$, the equation $u'=\sigma'u(k_+-k_-u^2)$ almost everywhere,
clock floors $\sigma'\ge1/10$ on $[0,t_1]$ and $\sigma'\ge2/5$ on $[t_1,\infty)$,
and the arithmetic condition $t_1/10+\frac25(t_2-t_1)\ge19/5$, it concludes
$u(t)\ge2/5$ for all $t\ge t_2$. Its instances \lean{staged_recovery_second}
($t_1=9$, $t_2=65/4$) and \lean{staged_recovery_third} ($t_1=65/4$, $t_2=347/16$)
are the two stages, and \lean{a_stage_deadline_lt_nine},
\lean{recovery_deadline_lt_38} and \lean{staged_deadline_lt_22} are the roundings.
The conventional parts are the invariance of the startup box, the existence of the
clocks with the stated almost-everywhere derivatives (the integral of a bounded
measurable function), the identification $\sigma_b'=a$ with the floors from stage
$a$, and the Riccati comparison~\eqref{u:eq:aenvelopes}.

\subsection{Registered reverse-rate bounds and recovery}
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-10-11-000020&version=1}{PALOMAR-2026-10-11-000020, version~1} records source commit \href{https://github.com/mmislan/palomar-quantitative-permanence/tree/e542422946035f4509e92c963b494e586105d09d}{revision \texttt{e54242294603}} and eighteen selected declarations. The principal correspondences are listed below. Except where a different namespace is printed, declaration names are in \lean{ReverseRateLimits}.

\begin{longtable}{>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}}
\caption{Selected reverse-rate statements and their manuscript counterparts.}\label{tab:formal-correspondence}\\
\toprule
Manuscript conclusion & Selected declaration or coverage\\
\midrule
\endfirsthead
\multicolumn{2}{l}{\tablename~\thetable\ (continued)}\\
\toprule
Manuscript conclusion & Selected declaration or coverage\\
\midrule
\endhead
Theorem~\ref{q:thm:general}: network-first geometric gap, rate-dependent reciprocal containment and global solutions
& \lean{general_quantitative_root}\\[3pt]
Theorem~\ref{q:thm:coupled}: prepared-basin existence, concentration bounds and residence by $(31/10)\lambda^{-1}$
& \lean{SharpRecovery.prepared_recovery_sharp}\\[3pt]
The designated witness and its $(400/1313)\lambda^{-1}$ necessary target time
& \lean{SharpRecovery.witness_sharp}\\[3pt]
Theorem~\ref{q:thm:global-clocks}: arbitrary positive seeds, global solutions and necessary inventory restoration/depletion times
& \lean{GlobalInventory.global_inventory_clocks}\\[3pt]
Reverse-exponent family, both concentration and worst-case prepared recovery orders
& \lean{SharpRecovery.family_root_sharp}; exact scale identities and cutoff comparisons are selected separately\\[3pt]
Common-clock transport, preparation identities and cumulative reverse-reaction requirements
& \lean{CommonClock.rescale_iff}, \lean{RecoveryCorollaries.scale_tradeoff}, \lean{ReactionExtent.restoration_extent}\\[3pt]
Constant-capacity inventory comparison, including zero capacity
& \lean{SharpRecovery.inventory_bottleneck}, \lean{SharpRecovery.inventory_unreachable}\\[3pt]
Abstract inverse-power clock and absence of a linear conservation law
& \lean{GlobalInventory.inventory_bottleneck_scaling}, \lean{RecoveryCorollaries.no_linear_inventory}\\[3pt]
Admitted parameters and family admission with arbitrary admitted prefactors
& \lean{QuantitativeRegistry.admitted_parameters}, \lean{QuantitativeRegistry.family_parameters}\\[3pt]
Open-range version of the state-dependent capacity comparison in Proposition~\ref{q:prop:bottleneck-state}
& \lean{QuantitativeRegistry.state_capacity_clock}: positive continuous capacity on an open convex range containing the trajectory and target; no inventory monotonicity assumption\\
\bottomrule
\end{longtable}

The exact eighteen statement names and complete independent Challenge definitions are preserved with the source archives. The registered endpoints include the exact exponent identities, original cutoff comparison and cutoff decimal identity in addition to the grouped rows above. Definitions of literal trajectories do not assume the corridor, residence deadline or witness conclusion. The interval expression checker and the polynomial identifications used for the eighteen inclusions in Appendix~\ref{q:app:certificate} are contained in the proof closure.

The stochastic absorbing-state correction and birth-process comparison, the parameter-corner optimization, and the reaction-flux bookkeeping used to instantiate the abstract inventory estimate remain conventional arguments. Proposition~\ref{q:prop:bottleneck-state} is proved conventionally at its displayed interval scope; the selected formal version explicitly assumes an open convex positive-capacity range. The saved trajectory is a numerical illustration and does not certify its sampled hitting time. No stochastic success probability, upper recovery deadline or whole-class sharp-corridor capture theorem is inferred.

\subsection{Sources, historical verification and computational material}
The registered source archives include independent Challenge statements, completed Solution entry points, the supporting proof modules, dependency pins, licenses and upstream attribution. The affine construction is attributed to the pinned OpenAI development~\cite{OpenAI2026Boundedness,OpenAI2026Uniform,OpenAI2026Formal}; the port preserves the mathematical dependencies rather than replacing them by additional axioms. The public registration records describe their historical verification. Saved local receipts additionally report independent comparison and six configured kernel checks. Neither those historical runs nor the public registry status is presented as a fresh proof replay for this manuscript edition.

The exact registered source archives and their registration records are preserved in \href{https://zenodo.org/records/23442569/files/formalization.zip}{\nolinkurl{formalization.zip}}. Figure producers, exact certificate data, saved trajectories, parameter-corner files and historical evidence are in \href{https://zenodo.org/records/23442569/files/computational-companion.zip}{\nolinkurl{computational-companion.zip}}. The manuscript, TeX source and both archives are publicly available together at \href{https://doi.org/10.5281/zenodo.23442569}{\nolinkurl{doi:10.5281/zenodo.23442569}}. The immutable formalization repositories are also linked through the two Palomar records above.

All manuscript figures are carried over from the source papers. Their saved solver settings and numerical status are retained: declared simulations illustrate the analytic statements, while rational interval inclusions and formal statement comparisons are distinct evidence channels. Preparation of this edition checked source identities, bibliographic records, TeX compilation and rendered pages. No Lean, Lake, independent kernel, research numerical solver or certificate producer was executed.

\paragraph{Acknowledgements.}
The affine permanence construction and its Lean formalisation are due to OpenAI~\cite{OpenAI2026Uniform,OpenAI2026Boundedness,OpenAI2026Formal} and are used here as an attributed input at a pinned revision.

\paragraph{Use of AI tools.}
Generative AI was used extensively for mathematical development, manuscript drafting, computations and Lean formalization under human direction.

\appendix\section{The certified interval inclusions}
\label{q:app:certificate}
Each row of Table~\ref{q:tab:certificate} is one proved inclusion: over the rational box on $(Q,A,B)$ shown, with $h\in(0,\tfrac1{600}]$, $u\in(0,\tfrac1{20}]$ and the prefactor intervals of~\eqref{q:eq:parameters}, the indicated normalised derivative lies in the enclosure. The sign or margin required by Lemma~\ref{q:lem:corridor} is read off the relevant endpoint; the enclosures are conservative, so the actual margins are larger than the required ones (for instance the lower $A$ entry slab certifies $R_A\ge0.278>\tfrac14$, the lower $B$ entry slab $R_B\ge1.389>1$ and the lower $Q$ entry slab $R_Q\ge0.1808>\tfrac1{10}$). The checker operates on a rational expression tree with atoms for the thirteen variables; the interval evaluation is proved sound for every real point of the box, the endpoint arithmetic is verified by Lean's kernel, and the identification of the expression trees with~\eqref{q:eq:RA}--\eqref{q:eq:RQ} is a separately proved polynomial identity.

\begin{table}[htb]
\centering\small\renewcommand{\arraystretch}{1.15}
\caption{The eighteen certified inclusions (enclosures rounded outward to four digits).}
\label{q:tab:certificate}
\begin{tabular}{llllll}
\toprule
name & function & $Q$ & $A$ & $B$ & certified enclosure\\
\midrule
outer $A$ lower & $R_A$ & $[1/4,1]$ & $3$ & $[1,3]$ & $[0.7830,\ 1.0701]$\\
outer $A$ upper & $R_A$ & $[1/4,1]$ & $5$ & $[1,3]$ & $[-1.2372,\ -0.9099]$\\
outer $B$ lower & $R_B$ & $[1/4,1]$ & $[3,5]$ & $1$ & $[3.4661,\ 8.1284]$\\
outer $B$ upper & $R_B$ & $[1/4,1]$ & $[3,5]$ & $3$ & $[-16.025,\ -7.4965]$\\
outer $Q$ lower & $R_Q$ & $1/4$ & $[3,5]$ & $[1,3]$ & $[0.9653,\ 1.0079]$\\
outer $Q$ upper & $R_Q$ & $1$ & $[3,5]$ & $[1,3]$ & $[-74.785,\ -7.9000]$\\
inner $A$ lower & $R_A$ & $[1/2,3/4]$ & $7/2$ & $[3/2,5/2]$ & $[0.3327,\ 0.5751]$\\
inner $A$ upper & $R_A$ & $[1/2,3/4]$ & $9/2$ & $[3/2,5/2]$ & $[-0.6774,\ -0.4149]$\\
inner $B$ lower & $R_B$ & $[1/2,3/4]$ & $[7/2,9/2]$ & $3/2$ & $[1.8653,\ 4.6560]$\\
inner $B$ upper & $R_B$ & $[1/2,3/4]$ & $[7/2,9/2]$ & $5/2$ & $[-7.0657,\ -3.1880]$\\
inner $Q$ lower & $R_Q$ & $1/2$ & $[7/2,9/2]$ & $[3/2,5/2]$ & $[0.1807,\ 0.7258]$\\
inner $Q$ upper & $R_Q$ & $3/4$ & $[7/2,9/2]$ & $[3/2,5/2]$ & $[-8.1258,\ -2.2276]$\\
entry $A$ lower & $R_A$ & $[1/4,1]$ & $[3,7/2]$ & $[1,3]$ & $[0.2780,\ 1.0701]$\\
entry $A$ upper & $R_A$ & $[1/4,1]$ & $[9/2,5]$ & $[1,3]$ & $[-1.2372,\ -0.4149]$\\
entry $B$ lower & $R_B$ & $[1/4,1]$ & $[7/2,9/2]$ & $[1,3/2]$ & $[1.3891,\ 7.1225]$\\
entry $B$ upper & $R_B$ & $[1/4,1]$ & $[7/2,9/2]$ & $[5/2,3]$ & $[-15.059,\ -3.1298]$\\
entry $Q$ lower & $R_Q$ & $[1/4,1/2]$ & $[7/2,9/2]$ & $[3/2,5/2]$ & $[0.1807,\ 1.0056]$\\
entry $Q$ upper & $R_Q$ & $[3/4,1]$ & $[7/2,9/2]$ & $[3/2,5/2]$ & $[-50.162,\ -2.2276]$\\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plainnat}\bibliography{refs}\end{document}